%% file: main.tex
\documentclass[10pt,a4paper]{article}
\usepackage[margin=0.86in]{geometry}
\usepackage{amsmath,amssymb,bm,graphicx,booktabs,hyperref,xcolor,microtype,titlesec,placeins}
\usepackage[numbers,sort&compress]{natbib}
\hypersetup{colorlinks=true,linkcolor=blue!70!black,citecolor=blue!70!black,urlcolor=blue!70!black}

\titleformat{\section}{\large\bfseries}{\thesection.\ }{0pt}{}
\titlespacing*{\section}{0pt}{13pt}{4pt}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection\ }{0pt}{}
\titlespacing*{\subsection}{0pt}{9pt}{3pt}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ve}[1]{\bm{#1}}

\title{\textbf{\Large Gate-induced mechanical torque in zero-field integer and fractional Chern insulators}}
\author{\textbf{Rongzhen Dai}\\[3pt]
\small Independent Researcher, Yangzhou, Jiangsu, China\\
\small \texttt{dairongzhen3@gmail.com} \quad|\quad ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent
At fixed particle number ($N$), a spatially uniform gate merely shifts the total energy of an electrically isolated zero-field Chern insulator and leaves its electronic angular momentum unchanged. Concentric inner-disk and outer-ring gates instead drive a local azimuthal Hall response and produce equal and opposite mechanical torques whenever their effective potentials over the electronic system sum to a spatial constant, with torque cancellation checked via the reversal-odd common-mode response and potential complementarity verified by independent electrostatic calibration. In the adiabatic bulk limit inside an integer or fractional Chern gap ($\sigma_{xy} = C_{\mathrm{Hall}}\,e^2/h$), the total rigid-rotation recoil scales with the Hall conductivity and the bare electron mass quantum $\mathcal{G}_{\mathrm{gm}} \equiv 2 m_e e / h = 4.405278 \times 10^{-16}\ \mathrm{N{\cdot}m{\cdot}s/(V{\cdot}m^2)}$ rather than the Bloch effective mass---protected against crystal-potential and Coulomb-interaction $O(c^0)$ renormalization by an exact four-component Dirac--Coulomb Gordon commutator---giving $\tau_{\mathrm{tot},z}(t) = -C_{\mathrm{Hall}}\,\mathcal{G}_{\mathrm{gm}}\,A_f\,\dot{V}_{\mathrm{in}}(t)$. How this total recoil is read out on the suspended crystal lattice depends on internal angular-momentum partitioning: independent spatial rotations of the crystal lattice and magnetic texture in a non-collinear Chern model yield opposing torques ($-0.482$ and $+1.512$, summing to $+1.030$ under rigid co-rotation), so the in-phase lattice-sensed sum can reverse sign depending on pinning and angular-momentum dissipation between the texture, lattice, and laboratory frame. Interacting exact diagonalization on an unprojected full two-band $4\times 3$ torus yields $C_{\mathrm{tot}} = -1$ and a $42$-state Laughlin particle entanglement gap across all $276$ eigenvalues, whereas on a separate finite $6\times 3$ cylinder the unprojected full two-band normalized orbital response depends on boundary twist, flux-threading origin, and particle sector ($-1.227$, $-0.948$, and $-1.176$ for $N_e = 4, 5, 6$, a $24.1\%$ magnitude increase from five to six particles). Finally, we propose comparing stationary and rigidly co-rotating superconducting shields---where the rigid co-rotation model predicts $>99\%$ drive suppression below $T_c$ at $B = 0$---and quantify finite-stiffness bounds, shield mechanical loading, effective integration times, and linearized joint two-frequency amplitude, readout-noise, and phase budgets required to separate fractional plateaus ($-2/3$ vs.\ $-3/5$).
\end{abstract}

\bigskip
\noindent\rule{\textwidth}{0.4pt}
\bigskip

\section{Introduction}

In a two-dimensional (2D) periodic potential under a perpendicular magnetic field, integer quantum Hall conductance is quantized in units of $e^2/h$ by a topological band invariant \cite{Thouless1982}. Breaking time-reversal symmetry on a lattice realizes an integer quantum anomalous Hall (Chern insulator) phase at zero external magnetic field \cite{Haldane1988}, while nearly flat bands with nontrivial Chern numbers were proposed to host interacting fractional counterparts \cite{Sun2011} and demonstrated numerically in zero-field fractional Chern insulators (FCIs) \cite{Regnault2011}. Experimentally, zero-field integer quantized anomalous Hall states have been observed in magnetically doped $(\mathrm{Bi,Sb})_2\mathrm{Te}_3$ thin films \cite{Chang2013}, and in moir\'e graphene orbital Chern insulators \cite{Serlin2020,Polshyn2020}. In atomically thin flakes of the intrinsic magnetic topological insulator $\mathrm{MnBi}_2\mathrm{Te}_4$, the zero-field anomalous Hall resistance reaches a large unquantized fraction of $h/e^2$ and becomes quantized under a moderate magnetic field \cite{Deng2020}. Zero-field fractional quantum anomalous Hall states have been observed in rhombohedral multilayer graphene \cite{Lu2024}. Fractional quantum anomalous Hall states at zero magnetic field have also been observed in twisted $\mathrm{MoTe}_2$ homobilayers \cite{Zeng2023,Cai2023,Park2023,Xu2023}. Inside an insulating bulk gap, the Hall conductivity equals the magnetic-field derivative of carrier density \cite{Streda1982}, while Berry-phase and quantum perturbation theories establish the bulk equilibrium orbital magnetization and its chemical-potential derivative across Chern gaps \cite{Xiao2010,Shi2007}, further formulated via Wannier polarization fields \cite{Mahon2023} and mean-field correlated-band theories \cite{Liu2026,Zhu2026}. In finite Chern insulators, chiral edge currents carry the in-gap magnetization slope $\partial M_{\mathrm{orb},z}/\partial\mu = -C_{\mathrm{Hall}}\,e/h$ \cite{Ceresoli2006,Zhu2020}, producing magnetization jumps imaged by scanning superconducting quantum interference device (nanoSQUID) magnetometry in integer \cite{Tschirhart2021} and fractional \cite{Redekop2024} phases.

Recent theoretical studies have examined equilibrium Bloch-electron orbital angular momentum \cite{Atencia2024}, spin--orbit-coupled magnetic moments \cite{Ado2026}, and current-induced spin- and orbital-angular-momentum transfer to a crystal lattice \cite{Go2020}; equilibrium orbital magnetization alone, however, does not specify how much physical mechanical angular momentum reaches a suspended, electrically isolated flake under an alternating-current (AC) gate voltage. Quantum Hall quantization in a rotating frame was formulated via generalized gravitomagnetic gauge fields for charged Hall fluids \cite{Fischer2001}, whereas trapped neutral fermions in rotating optical lattices exhibit a Coriolis St\v{r}eda density-plateau response \cite{Umucalilar2008}. Separately, potential gradients in gapped Chern insulators induce local perpendicular bulk Hall currents \cite{Self2020}, and radio-frequency Einstein--de Haas torsional magnetometry has been demonstrated in ferrimagnetic yttrium iron garnet microdisks \cite{Mori2020} and in ferromagnetic permalloy thin-film microstructures \cite{Fast2024}. Here we focus on two central results for zero-field Chern matter:
\begin{enumerate}
  \item \emph{Complementary concentric-gate parity, bare-mass recoil, and torque-channel attribution:} As a first testable baseline at fixed particle number $N$, a uniform gate leaves the electronic angular momentum unchanged, while inner-disk and outer-ring electrodes produce opposite torques whenever their effective potentials over the electronic system sum to a spatial constant (verified in situ via common-mode calibration), governed by $C_{\mathrm{Hall}}$ and the bare mass $m_e$---independent of band flatness, negative effective mass, and strong interactions in the adiabatic bulk incompressible limit. Distinct from this purely electrical complementary-gate reversal, splitting the spatial recoil in a non-collinear magnetic Chern insulator between crystal potential and magnetic texture leads to a damping- and pinning-dependent mechanical sign reversal of the sensed in-phase torque.
  \item \emph{Zero-field superconducting Meissner switch and calibrated readout:} Comparing a continuous rigidly co-rotating Al, Ti, or Nb superconducting shield against a mechanically decoupled stationary shield isolates the coupled rigid-body angular-momentum quench across $T_c$ at $B=0$, whose practical metrology we evaluate under shield mechanical loading and joint two-frequency, readout-noise, and residual-phase calibration against drive-frequency fundamental-harmonic ($1\omega$) capacitive backgrounds.
\end{enumerate}

In topological insulators, torsional frame deformations couple to a bulk dissipationless Hall viscosity \cite{Hughes2011}; by contrast, the gate-induced mechanical torque studied here is a uniform rigid-body angular-momentum transfer fixed by $C_{\mathrm{Hall}}$ and $m_e$. We establish both mechanisms through symbolic operator proofs, multi-scale continuum and four-component Dirac simulations, interacting integer and fractional Chern insulator exact diagonalization (ED), singularity-free London--Pearl electrodynamics, and a three-configuration experimental budget.

\section{Equilibrium Duality, Concentric Local-Gate Proof, and Torque Transfer}
\label{sec:theory}

\subsection{Sign Convention and Grand-Canonical Maxwell Reciprocity}

With electron charge $q = -e$ ($e > 0$), we define $C_{\mathrm{Hall}}$ via the Hall conductivity (verified by direct Kubo Berry-curvature integration on the checkerboard lattice, SM Sec.~S1):
\begin{equation}
  \sigma_{xy} = C_{\mathrm{Hall}}\,\frac{e^2}{h} = -C_{\mathrm{Berry}}\,\frac{e^2}{h}, \qquad
  C_{\mathrm{Berry}} = \frac{1}{2\pi}\int_{\mathrm{BZ}} \Omega_{xy}(\ve{k})\,\dd^2k,
  \label{eq:Hall_conv}
\end{equation}
where $\Omega_{xy} = -2\,\mathrm{Im}\langle\partial_{k_x}u|\partial_{k_y}u\rangle$. Combining the carrier-density St\v{r}eda derivative \cite{Streda1982} with the thermodynamic chemical-potential slope of equilibrium orbital magnetization \cite{Shi2007,Zhu2020} yields
\begin{equation}
  \left(\frac{\partial n}{\partial B_z}\right)_\mu = \left(\frac{\partial M_{\mathrm{orb},z}}{\partial\mu}\right)_{B_z=0} = -C_{\mathrm{Hall}}\,\frac{e}{h}.
  \label{eq:Streda_B}
\end{equation}

For a rigid 2D crystal of area $A$ rotating about $\hat{\ve{z}}$ at angular velocity $\Omega$ at $B_{\mathrm{ext}}=0$, the co-rotating Hamiltonian is $H_{\mathrm{rot}}(\Omega) = H_0 - \Omega \hat{J}_{\mathrm{el},z}$ with $\hat{J}_{\mathrm{el},z} = \sum_i(\hat{L}_{i,z}+\hat{S}_{i,z})$. Completing the square for each bare-mass electron (verified in SymPy, SM Sec.~S1) gives
\begin{equation}
  \frac{\hat{\ve{p}}_i^2}{2 m_e} - \Omega (\ve{r}_i \times \hat{\ve{p}}_i)_z
  = \frac{\big[\hat{\ve{p}}_i + e\,\ve{A}_{\mathrm{Cor}}(\ve{r}_i)\big]^2}{2 m_e} - \frac{1}{2} m_e \Omega^2 r_i^2,
  \qquad
  B_{\mathrm{Cor}} = (\nabla\times\ve{A}_{\mathrm{Cor}})_z = -\frac{2 m_e}{e}\,\Omega,
  \label{eq:coriolis_sq}
\end{equation}
with $\ve{A}_{\mathrm{Cor}}(\ve{r}) = (+\frac{m_e}{e}\Omega y,\,-\frac{m_e}{e}\Omega x,\,0)$. The centrifugal term vanishes from the $\Omega=0$ derivative, while spin Barnett coupling $-\Omega\hat{S}_{\mathrm{el},z}$ contributes only at perimeter order $O(R)$ versus $O(R^2)$ orbital angular momentum. In the thermodynamic limit (or after smoothing over edge levels within $\delta\mu \ll \Delta_{\mathrm{gap}}$), grand-potential reciprocity $\Omega_{\mathrm{grand}}(\mu,\Omega) = -k_B T\ln\mathrm{Tr}\,e^{-\beta(H_0-\mu\hat{N}-\Omega\hat{J}_{\mathrm{el},z})}$ yields
\begin{equation}
  \frac{1}{A}\left(\frac{\partial\langle\hat{J}_{\mathrm{el},z}\rangle}{\partial\mu}\right)_{\Omega=0}
  = -\frac{1}{A}\frac{\partial^2\Omega_{\mathrm{grand}}}{\partial\mu\,\partial\Omega}\bigg|_{\Omega=0}
  = \left(\frac{\partial n}{\partial\Omega}\right)_{\mu,\Omega=0}
  = \left(\frac{\partial n}{\partial B_z}\right)_\mu\frac{\partial B_{\mathrm{Cor}}}{\partial\Omega}
  = +C_{\mathrm{Hall}}\,\frac{2 m_e}{h},
  \label{eq:maxwell_duality}
\end{equation}
valid inside an incompressible integer or fractional gap, with bare mass $m_e$ entering prior to any Bloch-band projection. For comparison, in rotating superconductors the London magnetic moment is governed by the free-electron Cooper-pair mass up to small relativistic corrections debated between microscopic kinetic-energy estimates \cite{Cabrera1982,Tate1989} and thermodynamic analyses predicting cancellation to order $\tilde{\mu}/c^2$ \cite{Jiang2001}. In neutral Fermi gases trapped in rotating optical lattices, the Coriolis flux likewise links quantized mass-current Hall conductance to density plateaus via the atomic mass $M$ \cite{Umucalilar2008}; substituting $m_e \to M$ in Eq.~\eqref{eq:maxwell_duality} predicts per-cell filling shifts $\Delta\nu_{\mathrm{cell}} = 0.77\%$--$2.31\%$ across $^{40}\mathrm{K}$, $^{87}\mathrm{Rb}$, and $^{173}\mathrm{Yb}$ at $a_{\mathrm{opt}} = 532\ \mathrm{nm}$ and $15$--$50\ \mathrm{Hz}$ (SM Table~S9).

\subsection{Uniform-Gate Fixed-\texorpdfstring{$N$}{N} Null and Open-Reservoir Accounting}

Converting Eq.~\eqref{eq:maxwell_duality} into a mechanical torque requires specifying particle-number and boundary conditions:
\begin{enumerate}
  \item \emph{Isolated fixed-$N$ uniform gate:} For an electrically isolated disk with conserved $\hat{N}$, a uniform gate $H(t) = H_0 - u(t)\hat{N}$ ($u(t) = eV_g(t)$) commutes with $H_0$ and multiplies any fixed-$N$ state only by a global phase $\exp[\frac{i}{\hbar}N\int_0^t u(t')\,\dd t']$ (SM Sec.~S1). The gate-induced change in electronic angular momentum and the resulting mechanical torque vanish identically (even if the unperturbed ground state carries nonzero equilibrium orbital angular momentum).
  \item \emph{Reservoir-coupled open sample:} Allowing carrier exchange introduces an incoming angular-momentum flux $\Phi_J^{\mathrm{in}}$ into the balance $\dot{L}_{\mathrm{lat},z} = \tau_{\mathrm{ext}} + \Phi_J^{\mathrm{in}} - \dot{J}_{\mathrm{el},z} - \dot{L}_{\mathrm{EM},z}$. Perimeter contacts can inject $O(R^2)$ angular momentum that cancels $\dot{J}_{\mathrm{el},z}$, and grand-canonical equilibration across an insulating bulk imposes an additional slow-drive restriction $\omega\tau_{\mathrm{eq}} \ll 1$.
\end{enumerate}

\subsection{Concentric Local-Gate Theorem and Bulk--Edge Decoupling Proof}

Both obstructions are removed in a contactless, fixed-$N$ concentric local-gate stack. An isolated Chern disk of outer radius $R_{\mathrm{out}}$ sits symmetrically between top and bottom split graphite gates at $z = \pm d_1$: an inner circular gate of radius $R_g < R_{\mathrm{out}}$ driven at $V_{\mathrm{in}}(t)$ on both sides, and an outer annular gate ($r > R_g$) held at $0$ (or driven independently at $V_{\mathrm{out}}(t)$). Mirror symmetry $z \to -z$ eliminates the vertical displacement field ($D_z = 0$) and net axial force ($F_z = 0$) at the midplane, while idealizing the in-plane electrostatic shift under the inner gate as $U_g(r,t) = -u(t)f(r)$ with $u(t) = eV_{\mathrm{in}}(t)$ and idealized unit lever arm $\eta_g = 1$ (note that mirror symmetry alone does not fix the lateral profile or lever arm of physical finite electrodes). The smooth axisymmetric profile $f(r)$ transitions from $1$ ($r < R_g - w/2$) to $0$ ($r > R_g + w/2$) over a width $w$ separated by distance $d_{\mathrm{edge}} = R_{\mathrm{out}} - R_g - w/2$ from the outer boundary, with effective area $A_f \equiv \int f(r)\,\dd^2r \approx \pi R_g^2$.

For the fixed-$N$ Hamiltonian $H(u,\Omega) = H_0 - u\hat{N}_f - \Omega\hat{L}_{\mathrm{el},z}$ with $\hat{N}_f = \int f(r)\hat{n}(\ve{r})\,\dd^2r$, fixed-$N$ Maxwell reciprocity of the ground-state energy $E_N(u,\Omega)$ proves the first equality below:
\begin{equation}
  D_f \equiv \left(\frac{\partial\langle\hat{L}_{\mathrm{el},z}\rangle}{\partial u}\right)_{N,\Omega=0}
  = -\frac{\partial^2 E_N}{\partial u\,\partial\Omega}\bigg|_0
  = \left(\frac{\partial\langle\hat{N}_f\rangle}{\partial\Omega}\right)_{N,u=0}.
  \label{eq:local_maxwell}
\end{equation}
To connect Eq.~\eqref{eq:local_maxwell} to the quantized bulk coefficient, decompose total particle conservation $\delta N = \delta N_{\mathrm{in}} + \delta N_{\mathrm{out}} + \delta N_{\mathrm{edge}} = 0$ under an infinitesimal rotation $\delta\Omega$ in terms of the bulk compressibility $\chi_b = (\partial n/\partial\mu)_{\Omega=0}$, the bulk rotational St\v{r}eda coefficient $\alpha_S = (\partial n/\partial\Omega)_\mu = C_{\mathrm{Hall}}(2m_e/h)$, and the edge density of states $\rho_{\mathrm{edge}} > 0$ (which absorbs charge via an effective chemical-potential shift $\delta\mu_N$). Solving $A_b(\chi_b\delta\mu_N + \alpha_S\delta\Omega) + (\rho_{\mathrm{edge}}\delta\mu_N + \beta_{\mathrm{edge}}\delta\Omega) = 0$ for $\delta\mu_N$ and substituting into $\delta\langle\hat{N}_f\rangle = A_f(\chi_b\delta\mu_N + \alpha_S\delta\Omega)$ (verified in SymPy, SM Sec.~S1) yields
\begin{equation}
  \left(\frac{\partial\langle\hat{N}_f\rangle}{\partial\Omega}\right)_{N,u=0}
  = A_f\left[\alpha_S - \frac{\chi_b(A_b\alpha_S + \beta_{\mathrm{edge}})}{\rho_{\mathrm{edge}} + A_b\chi_b}\right]
  \xrightarrow{\chi_b \to 0}\;
  +C_{\mathrm{Hall}}\,\frac{2 m_e}{h}\,A_f \Big[1 + O(\xi^2/w^2,\,e^{-d_{\mathrm{edge}}/\xi})\Big],
  \label{eq:bulk_decouple}
\end{equation}
where $\xi$ is the bulk correlation length set by $\Delta_{\mathrm{gap}}$. In gapped Chern insulators, local St\v{r}eda and Chern markers exhibit exponentially localized bulk response away from boundaries \cite{Markov2024}. Within our two-region balance, algebraic decoupling at $\chi_b = 0$ is exact, while the remainder orders $O(\xi^2/w^2, e^{-d_{\mathrm{edge}}/\xi})$ are conditional estimates requiring spatial locality and scale separation $\xi \ll w, d_{\mathrm{edge}}$ (tested directly in real space below). Because fixed-$N$ conservation gives $D[1] \equiv 0$, complementary effective potentials $f_i + f_o = \mathrm{const}$ over the electronic system obey exact parity ($D[1-f] = -D[f]$), whereas physical finite electrodes producing effective profiles $f_i, f_o$ obey (SymPy, SM Sec.~S1)
\begin{equation}
  D_i + D_o = D[f_i + f_o], \qquad
  \epsilon_{\mathrm{cm}} \equiv \left|\frac{D_i + D_o}{D_i}\right|,
  \label{eq:three_gate}
\end{equation}
with $D_o = -D_i$ realized when $\epsilon_{\mathrm{cm}} \to 0$ (assuming $D_i \ne 0$; note that $D_{\mathrm{cm}} \equiv D[f_i+f_o] = 0$ verifies torque cancellation rather than guaranteeing $f_i+f_o$ is constant everywhere, since a nonconstant profile with equal disk mean and rim value still gives $D_{\mathrm{cm}} = 0$, SM Sec.~S1, while an inner disk well inside $R_{\mathrm{out}}$ enables an independent absolute-slope measurement via Eq.~\eqref{eq:bulk_decouple}). Indeed, terminating the outer ring flush at $r = R_{\mathrm{out}}$ with grounded exterior planes at $z = \pm d_1$ provides a direct boundary-condition counterexample (SM Sec.~S2): solving the axisymmetric Laplace equation for an incompressible disk with thin edge compensating charge and no self-consistent screening gives normalized $D/(\alpha_S\pi R_{\mathrm{out}}^2) = +0.490000$ (inner $0.7R_{\mathrm{out}}$), $+0.004432$ (outer ring, \emph{same sign}!), and $+0.494432$ (common mode) at $d_1/R_{\mathrm{out}} = 0.01$ (and $+0.009165 / +0.009944$ for the outer ring at $20\ \mu\mathrm{m}/30\ \mathrm{nm}$ and $1\ \mathrm{mm}/100\ \mathrm{nm}$). Extending the outer ring past $R_{\mathrm{out}}$ or adding a co-driven guard electrode restores complementarity (an overhang of $3.11\,d_1$---i.e.\ $\approx 93\ \mathrm{nm}$ on $20\ \mu\mathrm{m}$ and $310\ \mathrm{nm}$ on $1\ \mathrm{mm}$---strictly ensures $\epsilon_{\mathrm{cm}} < 1\%$ across all three unscreened cases, and $4.58\,d_1$ ensures $< 0.1\%$; real devices must account for gate gaps, exterior grounding, dielectrics, and finite edge width). Experiments should therefore measure inner, outer, and common-mode channels separately, check reversal-odd common-mode torque cancellation, and calibrate electrode potential complementarity independently before using common-mode signals for background subtraction.

In the bulk of a Chern insulator, a smooth electrostatic potential gradient induces a local perpendicular Hall current quantized by the Chern number without gapless bulk states \cite{Self2020}. Applied to our concentric geometry, the radial potential gradient $-\partial_r U_g$ drives an azimuthal Hall ring current $I_\phi^{\mathrm{Hall}} = -C_{\mathrm{Hall}}(e^2/h)V_{\mathrm{in}}(t)$ without requiring particle exchange with an external reservoir. Using the static susceptibility at a finite drive frequency additionally requires controlling low-energy excitations coupled to the gate and the measured observable: in the translation-invariant $6\times 3$ interacting cylinders of Sec.~\ref{sec:fci}, both operators preserve transverse momentum, so the lowest global excitation need not contribute (for $N_e = 4$, the global gap is $0.001331\,t_1$ whereas the lowest momentum-allowed transition lies at $\Delta_* = 0.021555\,t_1$; driving each of $N_e = 4, 5, 6$ at $\hbar\omega = 0.1\,\Delta_*$ shifts the dissipation-free moment response by $< 0.052\%$ relative to the static limit, SM Table~S8d, though this finite-cylinder check does not directly establish a universal device frequency limit where disorder or asymmetric contacts break momentum selection rules).

\subsection{Adiabatic Berry-Curvature Recoil, Torque Attribution, and Pinning-Dependent Sign Reversal}

To separate \emph{electronic angular-momentum change}, \emph{rigid co-rotation recoil}, and \emph{sensed resonator torque}, consider a fixed-$N$ system on a smooth isolated non-degenerate ground state $|0(\bm{\lambda})\rangle$ parameterized by slow mechanical angles $\theta_a$ and gate energy $u = e V_{\mathrm{in}}$. Defining the Berry connection $A_a = i\hbar\langle 0|\partial_a 0\rangle$ and curvature $F_{ab} = \partial_a A_b - \partial_b A_a$, the adiabatic effective Lagrangian $L_{\mathrm{eff}} = A_a\dot{\lambda}_a - E_0(\bm{\lambda})$ implies that, after subtracting conservative static torques, coordinate $\theta_a$ experiences the non-dissipative adiabatic recoil force
\begin{equation}
  \tau_{\theta_a}^{\mathrm{ad}}(t) = F_{\theta_a u}\,\dot{u}(t).
  \label{eq:berry_recoil}
\end{equation}
If the gate is axisymmetric ($[J_z, \hat{N}_f] = 0$) and the \emph{entire} co-rotating system---including boundaries and all coupled subsystems generated by $J_z$---satisfies unitary covariance
\begin{equation}
  H(\theta, u) = e^{-i\theta J_z/\hbar}\,H(0, u)\,e^{i\theta J_z/\hbar},
  \label{eq:rigid_cov}
\end{equation}
then the co-rotating gauge $|\tilde{0}(\theta,u)\rangle = e^{-i\theta J_z/\hbar}|0(0,u)\rangle$ gives $A_\theta = \langle\hat{J}_z\rangle$ and $\partial_\theta A_u = 0$, immediately yielding the rigid co-rotation recoil theorem:
\begin{align}
  F_{\theta u} &= -\left(\frac{\partial\langle\hat{J}_z\rangle}{\partial u}\right)_N,
  \qquad
  \tau_{\mathrm{tot},z}(t) = -C_{\mathrm{Hall}}\,\mathcal{G}_{\mathrm{gm}}\,A_f\,\dot{V}_{\mathrm{in}}(t),
  \label{eq:main_torque} \\
  \mathcal{G}_{\mathrm{gm}} &\equiv \frac{2 m_e e}{h} = 4.40527836 \times 10^{-16}\ \mathrm{N{\cdot}m{\cdot}s/(V{\cdot}m^2)},
  \nonumber
\end{align}
up to the finite-size corrections in Eq.~\eqref{eq:bulk_decouple}, negligible field angular momentum $|\dot{L}_{\mathrm{EM},z}/\tau_{\mathrm{tot},z}| \le 1.5\times 10^{-8}$ (Sec.~\ref{sec:meissner}), and $O(1/L)$ spin contributions (when multiple ground states are degenerate, the state or density matrix must be specified explicitly). Under $V_{\mathrm{in}}(t) = V_0\cos(\omega t)$, rigid co-rotation gives quadrature torque $\tau_{\mathrm{tot},z}(t) = +C_{\mathrm{Hall}}\,\mathcal{G}_{\mathrm{gm}}\,A_f\,\omega V_0\sin(\omega t)$ (identical to $\tau_{\mathrm{lat},z}(t) = +C_{\mathrm{Hall}}\,\mathcal{G}_{\mathrm{gm}}\,A_f\,\omega V_0\sin(\omega t)$ whenever all torque-bearing subsystems are rigidly bound to the lattice).

In spin--orbit-coupled solids, crystal-field and exchange potentials mediate angular-momentum transfer among electron orbital motion, spin, and the crystal lattice \cite{Go2020}. Crucially, Eq.~\eqref{eq:main_torque} constrains only the \emph{sum} of partial recoil coefficients $\sum_a F_{\theta_a u} = F_{\theta u}$ over independently rotatable degrees of freedom; it does not fix how $F_{\theta u}$ partitions among them (verified symbolically in SM Sec.~S1 on a two-angle $2\times 2$ model whose static Hamiltonian and total $-\partial_u\langle J_z\rangle$ are independent of the partition parameter $p \in \mathbb{R}$, even when $F_{\theta_A u} = p F_{\theta u}$ and $F_{\theta_B u} = (1-p) F_{\theta u}$ carry opposite signs). Introducing spatial rotation angle $\theta_{\mathrm{lat}}$ for crystal/texture coordinates and spin-axis angle $\theta_{\mathrm{spin}}$ for $H_0 = T + V_{\mathrm{scal}}(\ve{r}) + H_{\mathrm{ex}}(\ve{r})\cdot\ve{\sigma}$, SymPy verifies (SM Sec.~S1)
\begin{equation}
  -\frac{\partial H_0}{\partial\theta_{\mathrm{lat}}}\bigg|_0 = \frac{i}{\hbar}\big[\hat{L}_z,\,V_{\mathrm{scal}} + H_{\mathrm{ex}}\big] = \hat{\tau}_{\mathrm{scal}} + \hat{\tau}_{\mathrm{exch,orb}},
  \qquad
  -\frac{\partial H_0}{\partial\theta_{\mathrm{spin}}}\bigg|_0 = \frac{i}{\hbar}\big[\hat{S}_z,\,H_{\mathrm{ex}}\big] = -\dot{\hat{S}}_z,
  \label{eq:rot_torque}
\end{equation}
while non-axisymmetric Dirichlet walls add a boundary kinetic term $\hat{\tau}_{\mathrm{kin,bnd}} = (i/\hbar)[\hat{L}_z, T]$ that vanishes for circular walls. Each subsystem $a$ enters the resonator readout weighted by its own complex mechanical transfer function $T_a(\omega)$:
\begin{enumerate}
  \item \emph{Orbital moir\'e and collinear spin--orbit-coupled (SOC) Chern insulators} (e.g.\ twisted $\mathrm{MoTe}_2$, rhombohedral graphene, $\mathrm{Cr}$-$(\mathrm{Bi,Sb})_2\mathrm{Te}_3$ [Cr-BST], and $\mathrm{MnBi}_2\mathrm{Te}_4$): Both $V_{\mathrm{ee}}$ and uniform collinear exchange $M_z\sigma_z$ commute identically with $\hat{L}_z$, so there is no independent non-collinear magnetic-texture coordinate; orbital recoil transfers directly to the crystal lattice via $V_{\mathrm{ion}}(\ve{r})$, giving $\tau_{\mathrm{lat},z} = \tau_{\mathrm{tot},z}$.
  \item \emph{Non-collinear magnetic-texture Chern insulators} (such as the continuum skyrmion model below): Splitting spatial rotations into the explicit crystal lattice potential ($\theta_{\mathrm{lat}}$, coefficient $F_{\mathrm{lat}}$) and the magnetic exchange texture ($\theta_{\mathrm{tex}}$, coefficient $F_{\mathrm{tex}}$), and coupling $\theta_{\mathrm{tex}}$ to the suspended crystal via effective pinning stiffness $\kappa_{\mathrm{pin}}$ (about a stable total-energy equilibrium), inertia $I_{\mathrm{tex}}$, relative texture--lattice damping $\gamma_r$, and external laboratory damping $\gamma_g$, gives $K = \kappa_{\mathrm{pin}} + i\omega\gamma_r$, $Z_t = K - I_{\mathrm{tex}}\omega^2 + i\omega\gamma_g$, and $T_{\mathrm{pin}}(\omega) = K/Z_t$ (while eliminating $\theta_{\mathrm{tex}}$ shifts the lattice inverse mechanical response from $Z_l$ to $Z_l + K - K^2/Z_t$; SymPy, SM Sec.~S1). Setting $\gamma_r = 0$ (pure external damping $\gamma_g = \gamma_{\mathrm{tex}}$) yields
  \begin{equation}
    F_{\mathrm{sensed}}^{\mathrm{spatial}}(\omega) = F_{\mathrm{lat}} + F_{\mathrm{tex}}\,T_{\mathrm{pin}}(\omega),
    \qquad
    T_{\mathrm{pin}}(\omega) = \frac{\kappa_{\mathrm{pin}}}{\kappa_{\mathrm{pin}} - I_{\mathrm{tex}}\omega^2 + i\gamma_{\mathrm{tex}}\omega},
    \label{eq:pin_transfer}
  \end{equation}
  interpolating from co-rotation $F_{\mathrm{lat}} + F_{\mathrm{tex}}$ ($\omega \ll \omega_{\mathrm{pin}} = \sqrt{\kappa_{\mathrm{pin}}/I_{\mathrm{tex}}}$) to $F_{\mathrm{lat}}$ alone ($\kappa_{\mathrm{pin}} \to 0$ or $\omega \gg \omega_{\mathrm{pin}}$). In the external-damping model of Eq.~\eqref{eq:pin_transfer}, the in-phase spatial response has opposite signs in the weak- and strong-pinning limits when $F_{\mathrm{lat}}(F_{\mathrm{lat}} + F_{\mathrm{tex}}) < 0$ (opposite signs $F_{\mathrm{lat}} F_{\mathrm{tex}} < 0$ alone are insufficient, e.g.\ $F_{\mathrm{lat}} = -1, F_{\mathrm{tex}} = 0.3$). The calculated texture below satisfies this stronger condition. How this crossover manifests in lock-in readout depends on the angular-momentum dissipation channel, as quantified with fixed-frequency counterexamples in Sec.~\ref{sec:dirac} and SM Fig.~S1a--b.
\end{enumerate}

\section{Bare-Mass Universality, Finite-Size Convergence, and Relativistic Dirac Shifts}
\label{sec:dirac}

\subsection{Continuum Verification, 2D Size/Grid/Radius Scaling, and Direct Torque Decomposition}

We test Eqs.~\eqref{eq:maxwell_duality}--\eqref{eq:rot_torque} on the 2D continuum skyrmion Chern insulator $H = \hat{\ve{p}}^2/(2 m_0) + V_{\mathrm{scal}}(\ve{r}) + J\,\ve{n}(\ve{r})\cdot\ve{\sigma}$ ($a=2\pi$, $\hbar=1$, $V_{\mathrm{scal}} = -\alpha_g|\nabla\ve{n}|^2/(8m_0) + V_0(\cos x + \cos y)$; converged plane-wave effective masses at $N_{\max}=8$ in SM Sec.~S2). We separate single-component cylinder normalization ($C_{\mathrm{Hall}}\,m_0/h$ for $x\hat{p}_y$) from closed 2D full-$\hat{L}_z$ normalization ($C_{\mathrm{Hall}}\,2m_0/h$), and never divide by $C_{\mathrm{Hall}} = 0$.

\begin{table}[htbp]
  \centering
  \caption{Continuum verification across equilibrium open cylinders (single-component $x\hat{p}_y$ in $m_0/h$), rotational St\v{r}eda supercells (in $2m_0/h$), and isolated fixed-$N$ local-gate cylinders ($N_x=16$, with Ehrenfest identity residual $|\tau_{\mathrm{tot}}/\dot{u}+\partial_u L|$). Regime 8 is a gapped trivial control (bulk gap $+1.0638$, zero in-gap states on $40$-$k_y$ scan, St\v{r}eda $N(-1,0,+1)=(11,11,11)$); the gapless semimetallic $V_0=0$ case ($\Delta_{\mathrm{ind}} = -0.1076$) is archived in SM Sec.~S2.}
  \label{tab:T1_T2_summary}
  \scriptsize
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}lccccccc@{}}
    \toprule
    Regime & $C_{\mathrm{Hall}}$ & $m_{\mathrm{eff}}/m_0$ & Eq.\ cyl.\ raw & Eq.\ cent. & St\v{r}eda & Fixed-$N$ local & Identity res. \\
    & & ($N_{\max}=8$) & ($/(C m_0/h)$) & ($/(C m_0/h)$) & ($/(2m_0/h)$) & ($/(m_0 A_f/h)$) & ($|\tau_{\mathrm{tot}}/\dot{u}+\partial_u L|$) \\
    \midrule
    1. Moderate ($m_0=1.0, V_0=0$)            & $-1.000$ & $+1.94$  & $0.89163$ & $0.99051$ & $-1.000000$ & $-0.97314$ & $5.7\times 10^{-12}$ \\
    2. Ultra-flat ($m_0=1.0, V_0=-0.08$)      & $-1.000$ & $+11.37$ & $0.86618$ & $0.96878$ & $-1.000000$ & $-0.98610$ & $4.8\times 10^{-12}$ \\
    3. Negative $m_{\mathrm{eff}}$ ($M_z=-1$) & $+1.000$ & $-1.05$  & $0.86844$ & $0.95773$ & $+1.000000$ & $+0.99967$ & $3.8\times 10^{-11}$ \\
    4. Heavy bare ($m_0=2.5, V_0=+0.02$)      & $-1.000$ & $+1.70$  & $0.82819$ & $1.00002$ & $-1.000000$ & $-0.93765$ & $9.3\times 10^{-11}$ \\
    5. Light bare ($m_0=0.4, V_0=+0.10$)      & $-1.000$ & $+1.69$  & $0.85298$ & $0.99672$ & $-1.000000$ & $-0.97114$ & $3.6\times 10^{-12}$ \\
    6. Opp.\ chirality ($\chi=-1$)            & $+1.000$ & $+3.11$  & $0.88562$ & $0.98087$ & $+1.000000$ & $+0.98187$ & $9.1\times 10^{-12}$ \\
    7. Edge disorder ($V_{\mathrm{dis}}=0.15$)& $-1.000$ & $+11.37$ & $0.85976$ & $0.96690$ & ---         & ---        & --- \\
    8. Gapped trivial ($M_z=3, V_0=1.5$)      & $0.000$  & $+83.60$ & $0.00000^*$ & ---     & $0.000000$  & $+0.00034$ & $8.4\times 10^{-15}$ \\
    \bottomrule
  \end{tabular}
  \par\vspace{3pt}\noindent\begin{minipage}{\textwidth}\raggedright\scriptsize $^*$Unnormalized $A^{-1}\partial_\mu\langle xp_y\rangle/(m_0/h)=0$ from a $40$-$k_y$ scan finding zero in-gap states across bulk gap $+1.0638$.\end{minipage}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig1_BareMass_Universality_and_Duality.pdf}
  \caption{Bare-mass universality, 2D fixed-$N$ local-gate convergence, independent spatial torque splitting with pinning-induced sign reversal, and three-gate parity. (a) Signed bare-mass quantum across equilibrium cylinders (navy), rotational St\v{r}eda supercells (teal), and fixed-$N$ local-gate cylinders (crimson), including the gapped trivial control (gap $+1.064$); effective-mass scaling fails by $+11.37\times$ and $-1.05\times$. (b) 2D fixed-$N$ local-gate size scaling ($N=5\to 11$ cells, $6$ finite-difference [FD] points/cell) for $m_0=1.0$ (reaching $0.9975$ std, $1.0007$ inner), heavy $m_0=2.5$ ($V_0=0$: $0.9977$ std; small-gap $V_0=+0.02$: $0.8871$), and ultra-flat cylinder $1/N_x$ scaling extrapolating to $1.000011$ (gold star). (c) In-phase spatial recoil $\mathrm{Re}\,F_{\mathrm{sensed}}^{\mathrm{spatial}}(\omega)$ (referenced to gate-drive velocity $\dot{u}$ with loaded mechanical susceptibility divided out) across $\omega/\omega_{\mathrm{pin}}$ at $10$ pts/cell ($F_{\mathrm{lat}} = -0.48209, F_{\mathrm{tex}} = +1.51184$): external damping crosses zero at $\omega/\omega_{\mathrm{pin}} = 0.622$ ($Q=0.5$; $\mathrm{Im}\,F = -0.978$) and $0.994$ ($Q=5$; $\mathrm{Im}\,F = -7.577$), whereas pure relative damping shifts the $Q=0.5$ crossing to $2.772$ (SM Fig.~S1a--b). Inset: independent mixed Berry curvature $F_{\theta_a u}$ across $6, 8, 10$ pts/cell. (d) Isolated fixed-$N$ three-gate parity on $7\times 7$ squares showing inner disk $f$, opposite outer ring $1-f$, and uniform-gate null ($<2\times 10^{-13}$, with algebraic Ehrenfest residuals $< 10^{-13}$).}
  \label{fig:fig1}
\end{figure}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig2_Spatial_Kernel_and_Chern_Marker.pdf}
  \caption{Real-space orbital susceptibility kernel $(\pi/m_0)k_i = (\pi/m_0)\partial_\Omega n_i$ versus matched-projector local Chern marker $c_i = 4\pi\,\mathrm{Im}\,\mathrm{tr}_s(PXQYP)_{ii}$ on isolated fixed-$N$ $7\times 7$ squares ($6$ pts/cell, $\sum_i k_i = 0$). Top row (a--c): standard parameters ($m_0=1.0, V_0=0, N_{\mathrm{occ}}=45$), showing an incompressible bulk plateau (central $3\times 3$ average $-0.97102$) balanced by positive outer-ring boundary compensation ($+0.86792$), with standard-gate difference $+0.01363$ shrinking to $+0.00329$ on the $9\times 9$ square. Bottom row (d--f): small-gap heavy-mass parameter row ($m_0=2.5, V_0=+0.02, N_{\mathrm{occ}}=46$), where finite-gap spectral deviations extend into the interior (central cell $-0.87746$, gate difference $+0.08305$). Right panels use a separate diverging scale.}
  \label{fig:fig2}
\end{figure}

Four quantitative findings emerge from Table~\ref{tab:T1_T2_summary}, Figs.~\ref{fig:fig1}--\ref{fig:fig2}, and SM Tables~S1--S5:
\begin{enumerate}
  \item \emph{Bare-mass lock across cylinder and 2D local-gate scaling:} Across $m_{\mathrm{eff}}/m_0 \in [-1.05, +11.37]$ and $m_0 \in [0.4, 2.5]$, all topological regimes lock to $C_{\mathrm{Hall}}\,m_0/h$ (ultra-flat $1/N_x$ cylinder extrapolation reaches $1.000011$, residual $1.06\times 10^{-5}$, Fig.~\ref{fig:fig1}b; closed 2D equilibrium full-$\hat{L}_z$ squares reach $A_{\mathrm{eff}}$-corrected $0.95914$ at $8\times 8$, SM Table~S2). On isolated fixed-$N$ 2D open squares solved via preconditioned conjugate gradients (residual $\le 1.2\times 10^{-9}$, SM Table~S3), standard $m_0=1.0$ converges monotonically with system size $N=5\to 7\to 9\to 11$ from $-0.88286 \to -0.96306 \to -0.99011 \to -0.99755$ (standard gate $r_1=0.14L, r_2=0.33L$) and $-0.93150 \to -0.98467 \to -0.99877 \to -1.00066$ (inner gate $0.10L, 0.25L$). A five-radius scan at $N=9$ confirms a flat plateau ($-0.99860$ and $-0.99877$ for the two innermost gates) that rolls off gently to $-0.95484$ as the gate edge approaches the outer boundary ($r_2 = 0.40L$), while grid refinement at $N=7$ ($\mathrm{pts}=6\to 10$) reduces discretization error from $-0.96306$ to $-0.97260$.
  \item \emph{Real-space bulk plateau, boundary compensation, and matched-projector local Chern marker:} Evaluating the site-resolved response $k_i = \partial_\Omega n_i$ ($\sum_i k_i = 0$ to $10^{-14}$) directly on the fixed-$N$ squares reveals how quantized interior response coexists with boundary compensation (Fig.~\ref{fig:fig2}, SM Table~S4c): from $7\times 7$ to $9\times 9$ standard squares, the central $3\times 3$ cell average tightens from $-0.97102$ to $-0.99389$ while the compensating outer perimeter ring rises from $+0.86792$ to $+1.30310$. In the flat-band limit of a topological band projector, the equilibrium local St\v{r}eda charge response reduces to the local Chern marker \cite{Markov2024}. Consistently, flattening our single-particle spectrum to $H_{\mathrm{flat}} = Q = 1-P$ under the identical discrete velocity rule gives $k_i^{\mathrm{flat}} = 4m_0\,\mathrm{Im}\,\mathrm{tr}_s(PXQYP)_{ii}$ (verified symbolically and numerically to $<10^{-9}$). Comparing the orbital response against the matched-projector local Chern marker isolates finite-size spectral dispersion: the standard-gate difference shrinks from $+0.01363$ ($-0.96306$ vs.\ $-0.97669$) at $7\times 7$ to $+0.00329$ ($-0.99011$ vs.\ $-0.99340$) at $9\times 9$. On the small-gap heavy-mass row ($m_0=2.5, V_0=+0.02, N_{\mathrm{occ}}=46$), deviations extend into the interior (central cell $-0.87746$, standard gate $-0.82049$ vs.\ marker $-0.90354$, difference $+0.08305$; because mass, $V_0$, and occupancy all differ from the standard row, this shift cannot be attributed solely to bare mass). Removing the gap-narrowing $V_0=+0.02$ term while keeping $m_0=2.5$ ($V_0=0$) restores rapid size convergence across $N=7\to 11$ to $-0.99774$ (std) and $-1.00071$ (inner; Fig.~\ref{fig:fig1}b).
  \item \emph{Independent spatial rotations and pinning-induced sign reversal:} Computing the mixed Berry curvature $F_{\theta_a u}$ directly from four-corner occupied Slater determinant overlaps (using $C_4$ symmetry blocks, step $5\times 10^{-5}$, zero commutator input, with square walls and spin axes held fixed) on the ultra-flat $7\times 7$ square ($V_0=-0.08$, $40$ occupied) separates the explicit crystal potential $V_0(\cos x + \cos y)$ from the magnetic exchange texture and its gradient potential $-\alpha_g|\nabla\ve{n}|^2/(8m_0)$ (Fig.~\ref{fig:fig1}c inset, SM Table~S4b): across $6, 8, 10$ pts/cell, rotating the explicit lattice alone gives $-0.62502, -0.52544, -0.48209$, rotating texture + gradient gives $+1.54994, +1.53852, +1.51184$, and co-rotation gives $+0.92492, +1.01308, +1.02975$ (additivity matches co-rotation to $< 4\times 10^{-7}$). Crucially, the partition also depends on microscopic attribution of the gradient potential: assigning $-\alpha_g|\nabla\ve{n}|^2/(8m_0)$ to the lattice instead of the texture at $6$ pts/cell shifts the two components to $-1.37030$ and $+2.29522$ while leaving co-rotation identically $+0.92492$. Entering Eq.~\eqref{eq:pin_transfer} at $10$ pts/cell satisfies $F_{\mathrm{lat}}(F_{\mathrm{lat}}+F_{\mathrm{tex}}) = -0.4964 < 0$ and yields $F_{\mathrm{sensed}}^{\mathrm{spatial}}(\omega) = -0.48209 + 1.51184\,T_{\mathrm{pin}}(\omega)$ (Fig.~\ref{fig:fig1}c). Referencing lock-in detection to the drive velocity $\dot{u}$ and dividing out the loaded mechanical response, the fixed-pinning frequency sweep reverses $\mathrm{Re}\,F_{\mathrm{sensed}}^{\mathrm{spatial}}$ at $\omega/\omega_{\mathrm{pin}} = 0.6219$ ($Q=0.5$, quadrature $\mathrm{Im}\,F = -0.9778$) and $0.9937$ ($Q=5$, $\mathrm{Im}\,F = -7.5768$), while $|F_{\mathrm{sensed}}^{\mathrm{spatial}}| \ge 0.4821$ everywhere; pure relative damping shifts these frequency crossings to $2.7724$ and $1.0138$. By contrast, sweeping $\kappa_{\mathrm{pin}}$ at fixed frequency with pure relative damping ($\gamma_g = 0, \gamma_r/(I_{\mathrm{tex}}\omega) = 1$) gives $\mathrm{Re}\,F = +0.2738 > 0$ at $\kappa_{\mathrm{pin}} = 0$ (quadratic numerator discriminant $-1.9559 < 0$), remaining strictly positive for all $\kappa_{\mathrm{pin}} \ge 0$ with no sign reversal (SM Sec.~S2, Fig.~S1a--b). Furthermore, because pure electronic second angle derivatives on the fixed-wall $7\times 7$ square are grid-dependent and negative, $\kappa_{\mathrm{pin}}$ here represents effective stiffness about a stable total-energy equilibrium (including non-electronic restoring forces), and Fig.~\ref{fig:fig1}c holds the electronic coefficients fixed while isolating mechanical transfer. This mechanism is distinct from the complementary concentric-gate reversal of Fig.~\ref{fig:fig1}d, applies specifically to non-collinear magnetic textures, and requires verifying equilibrium stability and dissipation pathways in any physical device.
  \item \emph{Algebraic Ehrenfest residual versus real-space discretization error:} On the $7\times 7$ ($m_0=1.0, \mathrm{pts}=6$) square (SM Table~S4), commutator decomposition gives $\tau_{\mathrm{scal}} = -0.01476$, $\tau_{\mathrm{exch,orb}} = +0.99630$, and $\tau_{\mathrm{kin,bnd}} = -0.01847$ (sum $+0.96306$, algebraic residual $2.3\times 10^{-15}$); on the ultra-flat square, $\tau_{\mathrm{scal}} + \tau_{\mathrm{exch,orb}} = -0.97212 + 1.97842 = +1.00630$, and adding the corner boundary term $-0.00167$ yields $+1.00463$. Replacing square walls by a smooth circular wall drives $\tau_{\mathrm{kin,bnd}}$ from $-0.01847$ to $-0.00000$, while spin-orientation curvature $F_{\theta_{\mathrm{spin}} u} = -2.17\times 10^{-5}$ vanishes at $O(1/L)$. Comparing direct angle Berry curvature on the standard $7\times 7$ square ($\mathrm{pts}=6$: scalar $-0.12054$, exchange $+1.10394$, co-rotation $+0.98340$) against the commutator pieces ($-0.01476, +0.99630$, sum $+0.98154$) reveals $\approx 0.106$ and $0.108$ per-piece offsets that cancel largely in the sum because central finite differences violate the continuum product rule at $O(\Delta x^2)$ (SymPy, SM Sec.~S1). Throughout, we therefore separate machine-precision algebraic commutator residuals from real-space discretization errors.
\end{enumerate}

\subsection{Relativistic Four-Component Dirac--Coulomb Identity and Signed \texorpdfstring{$O(c^{-2})$}{O(c-2)} Shifts}

Effective-mass Pauli--Rashba models fail to recover bare-mass quantization: for $H_{\mathrm{PR}} = \hat{\ve{p}}^2/(2m_{\mathrm{eff}}) + \alpha_R(\hat{p}_x\sigma_y - \hat{p}_y\sigma_x)$, SymPy gives the extensive anomaly $m_e(\ve{r}\times\hat{\ve{v}}_{\mathrm{PR}})_z - (m_e/m_{\mathrm{eff}})\hat{L}_z = -m_e\alpha_R(x\sigma_x + y\sigma_y)$. Starting instead from the many-body four-component Dirac--Coulomb Hamiltonian with arbitrary nuclear crystal potential $V_{\mathrm{ion}}(\ve{r}_i)$ and Coulomb interaction $V_{\mathrm{ee}}(|\ve{r}_i-\ve{r}_j|)$,
\begin{equation}
  H_{\mathrm{DC}} = \sum_{i=1}^N \Big[ c\,\ve{\alpha}_i \cdot \hat{\ve{\pi}}_i + \beta_i m_e c^2 + V_{\mathrm{ion}}(\ve{r}_i)\,\mathbb{I}_4 \Big]
  + \frac{1}{2}\sum_{i\neq j} V_{\mathrm{ee}}(|\ve{r}_i - \ve{r}_j|)\,\mathbb{I}_4^{(i)}\mathbb{I}_4^{(j)},
  \label{eq:H_DC}
\end{equation}
both $V_{\mathrm{ion}}$ and $V_{\mathrm{ee}}$ commute identically with the Gordon generator $\hat{G}_z \equiv \sum_i \beta_i(x_i\alpha_{i,y} - y_i\alpha_{i,x})$, giving the exact operator identity (SymPy, SM Sec.~S1)
\begin{equation}
  \big[H_{\mathrm{DC}},\,\hat{G}_z\big]
  = 2 m_e c^2 \sum_i (\ve{r}_i \times \ve{\alpha}_i)_z
  - 2 c \sum_i \beta_i \big[ (\ve{r}_i \times \hat{\ve{\pi}}_i)_z + \hbar \Sigma_{i,z} \big].
  \label{eq:DC_commutator}
\end{equation}
Under projection $P$ ($Q=1-P$), $P[H_{\mathrm{DC}},\hat{G}_z]P = [PH_{\mathrm{DC}}P, P\hat{G}_z P] + PH_{\mathrm{DC}}Q\hat{G}_z P - P\hat{G}_z Q H_{\mathrm{DC}}P$: if $P$ is the exact spectral projector of full $H_{\mathrm{DC}}$ then $PH_{\mathrm{DC}}Q = QH_{\mathrm{DC}}P = 0$. For a spectral projector $P$ commuting with a reference Hamiltonian $H_0$, the off-diagonal block is $PH_{\mathrm{DC}}Q = P(H_{\mathrm{DC}} - H_0)Q$; for a free Dirac reference, both the ionic potential $V_{\mathrm{ion}}$ and the electron--electron interaction $V_{\mathrm{ee}}$ contribute in general (verified explicitly in SM Sec.~S1 by a two-electron counterexample at $m=c=1, p=3/4$ with nonzero antisymmetrized transition amplitude $-p/(2E) = -3/10$). Any many-body $O(c^{-2})$ bound requires separate interaction-scale and gap assumptions beyond this algebraic block identity; the single-particle cylinder illustration below retains only $V_{\mathrm{ion}}$. Finite strips additionally carry a lower-spinor boundary term $\mathcal{B}_w = \frac{\hbar}{2}[x w^\dagger\sigma_z w]_0^{L_x}$. Decomposing each spinor into upper ($u$) and lower ($w$) components yields at $\ve{A}=0$
\begin{equation}
  \langle\hat{J}_{\mathrm{el},z}\rangle + \frac{2 m_e}{e}\langle\mathcal{M}_{\mathrm{orb},z}\rangle
  = 2\langle\hat{L}_{w,z}\rangle - \frac{\hbar}{2}\langle\hat{S}_{u,z}\rangle + \frac{3\hbar}{2}\langle\hat{S}_{w,z}\rangle,
  \label{eq:DC_exact_residual}
\end{equation}
showing zero $O(R^2 c^0)$ band-mass or atomic-SOC renormalization from $V_{\mathrm{ion}}$ and $V_{\mathrm{ee}}$, $O(a/R)$ edge-spin suppression ($\approx 5.8\times 10^{-5}$ at $R=10\ \mu\mathrm{m}$), and an $O(c^{-2})$ small-component shift $2\langle\hat{L}_{w,z}\rangle$. For comparison, relativistic kinetic-energy corrections of order $O(v_F^2/c^2)$ to the rotating-superconductor London moment were predicted theoretically in Ref.~\cite{Cabrera1982}. Precision rotating-ring magnetometry on superconducting niobium subsequently probed this relativistic regime experimentally, measuring $m'/(2m_e) = 1.000084(21)$ \cite{Tate1989}.

Phenomenological exchange fields behave differently depending on collinearity (SymPy, SM Sec.~S1): a uniform \emph{collinear} exchange term $\beta M_z \Sigma_z$ commutes identically with $\hat{G}_z$ ($[\beta M_z\Sigma_z, \hat{G}_z] \equiv 0$, adding zero correction), whereas a \emph{non-collinear} exchange texture $H_{\mathrm{ex}} = \beta\ve{J}(\ve{r})\cdot\ve{\Sigma}$ introduces $[H_{\mathrm{ex}}, \hat{G}_z] = 2(x J_y - y J_x)\gamma_5$ ($2 x J_y \gamma_5$ on a cylinder). We evaluate all four signed terms directly on a topological four-component Dirac skyrmion cylinder ($V_0=-0.08, J=4.0$, verified bulk $C_{\mathrm{Hall}}=-1.000000$, bulk gap $0.0863\text{--}0.0920$, in-gap right-edge weight $w_R > 94.8\%$, $N_s = 96\text{--}120$; Fig.~\ref{fig:fig3}a and SM Table~S5). At $c=40$, the $c^2$-scaled terms are:
\begin{itemize}
  \item Small-component shift $+c^2\cdot 2(L_w+S_w)/J = +0.3426$ (integrated $\partial_\mu$ branch: $+0.3533$),
  \item Non-collinear exchange shift $-c^2\mathcal{E}_{\gamma_5}/J = -0.9740$,
  \item Lower-spinor boundary term $-c^2\mathcal{B}_w/J = -0.0033$,
  \item Finite-$N_s$ ($N_s=120$) basis identity residual $-0.0093$ (archived in SM Table~S5; shrinks monotonically under $N_s$ refinement),
  \item \textbf{Total relativistic shift} $c^2(J-M)/J = -0.6440$ ($-0.644$; integrated $\partial_\mu$ branch: $-0.6966$).
\end{itemize}
Because the negative non-collinear $\gamma_5$ contribution outweighs the positive small-component shift by nearly $3\times$, the total shift in the non-collinear Dirac skyrmion model has the \emph{opposite sign} to the small-component term alone, while remaining strictly $O(c^{-2})$ across $c = 5 \to 40$ ($-0.6377 \to -0.6440$) and converging cleanly under basis refinement ($N_s = 48\to 120$ at $c=40$ reduces $|\epsilon|/|J-M|$ from $23.8\%$ to $1.4\%$ with zero sign flip). Adding a short-range heavy-atom crystal potential $V_{\mathrm{atom}} = 0.35$ at $c=12$ preserves $C_{\mathrm{Hall}}=-1$ ($w_R = 94.4\%$) with $2(L_w+S_w)/J = +2.33\times 10^{-3}$ tracking $\langle T_{\mathrm{kin}}\rangle/(m_0 c^2) = 2.15\times 10^{-3}$. For collinear exchange ($J_x = J_y = 0$), the exchange commutator vanishes identically; the remaining relativistic correction depends on the lower spinor, the boundary conditions, and the projection used (the positive sign above applies specifically to the computed small-component term $2(L_w+S_w)/J$).

\section{Interacting Fractional Chern Insulator Exact Diagonalization}
\label{sec:fci}

We adopt the two-band topological checkerboard-lattice model with nearest-neighbor, next-nearest-neighbor, and third-nearest-neighbor hoppings ($t_1=1$, $t_2 = 1/(2+\sqrt{2})$, $t_3 = 1/(2+2\sqrt{2})$, staggered flux $\phi = \pm\pi/4$) introduced in Ref.~\cite{Sun2011}, where spinless fermions at $\nu = 1/3$ filling with nearest-neighbor repulsion $V_1$ form a zero-field Laughlin-like FCI \cite{Regnault2011}. Retaining the full single-particle band dispersion, we characterize fractional topological order, test finite-flux St\v{r}eda consistency, and compute the fixed-$N$ gate response on finite tori and cylinders by ED.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig3_Dirac_Gordon_and_FCI_ED.pdf}
  \caption{Signed four-component Dirac shifts and interacting $\nu = 1/3$ FCI exact diagonalization. (a) Signed $c^2$-scaled relativistic terms on the verified topological Dirac cylinder ($C_{\mathrm{Hall}}=-1$, $w_R > 94.8\%$): positive small-component shift ($+0.343$ at $c=40$), negative non-collinear exchange $\gamma_5$ shift ($-0.974$), small boundary term ($-0.0033$), and opposite-sign total shift ($-0.644$ single-state, $-0.697$ integrated $\partial_\mu$ branch). (b) Particle entanglement spectra $\xi = -\ln\lambda$ of the equal-weight three-state projector ($V_1=3t_1$) plotted against rank divided by the Laughlin $(1,3)$ count: unprojected full two-band $4\times 3$ ($N_A=2$, count $42$; confirmed across all $276$ reduced-density-matrix [RDM] eigenvalues at $8/8$ twists and $V_1=2,3$) alongside lower-band projected $4\times 3$ ($42$), $5\times 3$ ($75$), and $6\times 3$ ($117$ for $N_A=2$, $330$ for $N_A=3$), plus full two-band $C_{\mathrm{tot}} = -1$ ($6\times 6, 8\times 8$ grids). (c) Complete projected $5\times 3$ ($30$-site, $16$ sectors plus variational lower bounds) chemical-potential phase map across $N_\phi^{\mathrm{Cor}} = 0,1,2,3$: all three open $\mu$ windows---$(5,4,4,4)$, $(5,5,4,4)$, and $(5,5,5,4)$---share endpoint difference quotient $\Delta N_e/\Delta N_\phi^{\mathrm{Cor}} = -1/3$ (with all sectors outside $N_e \in \{4,5\}$ higher by $>0.0333\,t_1$; dotted teal line marks $\mu_{\mathrm{mid}} = -1.5682$). (d) Orbital response on a finite interacting $6\times 3$ cylinder ($N_e=5, V_1=3t_1$) at sampled boundary twists $\theta_y/\pi$: unprojected full two-band response ($-0.948$ at $\theta_y=0$, range $[-0.983, -0.796]$ across sampled twists) versus lower-band projection ($-0.999$ at $\theta_y=0$, range $[-1.070, -0.466]$ across sampled twists, reaching $-1.06969$ at $1.65\pi$); open symbols mark the degenerate $K_y=0,2$ crossing at $\theta_y=\pi/2$ (fixed-sector slopes), teal markers at $\theta_y=0$ show the flux-origin path spread $x_0 = \pm 1$ ($-0.896$ to $-1.000$), and lines connecting points guide the eye.}
  \label{fig:fig3}
\end{figure}

Four many-body diagnostics establish fractional phase identity and orbital response (SM Tables~S6--S8):
\begin{enumerate}
  \item \emph{Full two-band many-body Chern number and matched-filling trivial comparison:} Discretized Brillouin-zone Chern numbers for multiplet manifolds can be evaluated gauge-invariantly using non-Abelian link determinants \cite{Fukui2005}. Applying this discretized twist-grid formulation without lower-band projection---retaining all $24$ real-space orbitals and $N_e = 4$ fermions ($\dim = 10{,}626$, $V_1 = 3t_1$, $\phi = +\pi/4$) on the $4\times 3$ torus---yields a total three-state Chern number $C_{\mathrm{tot}} = -1$ (three-state average Hall coefficient $-1/3$) on both $6\times 6$ and $8\times 8$ twist grids: $\min(E_4 - E_3) = 0.069734\,t_1$ ($6\times 6$) and $0.071293\,t_1$ ($8\times 8$), maximum three-state spread $0.032146\,t_1$ and $0.033518\,t_1$, minimum link determinant modulus $0.932908$ and $0.961597$, and maximum common-node energy difference $< 10^{-13}\,t_1$ ($3.38\times 10^{-14}\,t_1$; SM Table~S6). We report the three-state total Chern number and its three-state average rather than assigning fractional Chern numbers to individual crossing branches, and note that sampled-grid minimum gaps do not constitute a rigorous continuous-torus lower bound. For trivial comparison at $M_{\mathrm{triv}} = 3.5\,t_1$, the filled-band benchmark ($N_e = 12$, single Slater determinant, single-particle gap $4.65685\,t_1$) gives $C = 0$, whereas at \emph{matched fractional filling} ($N_e = 4$, $V_1 = 3t_1$) the lowest three states lose isolation in both representations: in the unprojected full two-band model at $(\theta_x,\theta_y) = (0,\pi)$, $E_4 - E_3 = 3.55\times 10^{-15}\,t_1$ (states $3$--$6$ near $-18.050046\,t_1$), ruling out an isolated three-state manifold across twist space, while lower-band projection exhibits crossings ($E_4 - E_3 < 10^{-9}\,t_1$) at $12/36$, $14/64$, and $26/144$ nodes on $6\times 6, 8\times 8, 12\times 12$ grids (whereas $M = 0$ maintains $\min(E_4 - E_3) \ge 0.134236\,t_1$; SM Table~S6).
  \item \emph{Particle entanglement spectrum (PES) Laughlin counting versus stripe charge-density-wave (CDW) control:} Although tracked $\theta_y \in [0, 6\pi]$ spectral flow on the $4\times 3$ torus exhibits a 3-cycle monodromy ($|\mathrm{Tr}\,W_{2\pi}| = 2.16\times 10^{-15}$, $\min|\mathrm{diag}(W_{6\pi})| = 1.000000$), a four-particle diagonal stripe-CDW product state (filling one of three periodic $y$-rows with zero hopping and $C_{\mathrm{tot}} = 0$) reproduces the exact same 3-cycle, zero-trace Wilson loop under large gauge transformation (while at $N_e = 6$, $\exp(-2\pi i N_e j/3) = 1$ gives $W_{2\pi} = I_3, |\mathrm{Tr}\,W_{2\pi}| = 3$; SM Table~S6). Particle entanglement spectra of the equal-weight three-state ground-state projector count Laughlin quasihole excitations in FCIs \cite{Regnault2011} and distinguish fractional topological order from competing CDW states \cite{Bernevig2012ThinTorus}. Following this protocol, we diagonalize the trace-normalized $N_A$-particle RDM of $P_3/3$ ($\xi_i = -\ln\lambda_i$, Fig.~\ref{fig:fig3}b and SM Table~S6). In the \emph{unprojected full two-band} $4\times 3$ model ($N_A = 2$, checking all $276$ eigenvalues and all $275$ adjacent gaps across $8$ points at $\theta_x = 0$, $V_1/t_1 \in \{2, 3\}$, and $\theta_y/\pi \in \{0, 0.5, 1.0, 1.5\}$), every point places its largest adjacent gap strictly at the $(1,3)$ Laughlin count $42$ rather than the ideal stripe rank $18$: $\Delta\xi_{42} = 2.934$ ($\theta_y/\pi = 0, 1$) and $2.580$ ($0.5, 1.5$) at $V_1 = 2t_1$, and $2.798$ ($0, 1$) and $2.459$ ($0.5, 1.5$) at $V_1 = 3t_1$ (low-6 residual $< 1.6\times 10^{-12}$). Across larger \emph{lower-band projected} tori at $V_1 = 3t_1$, the largest gap likewise tracks the Laughlin counts rather than ideal stripe ranks $3\binom{N_e}{N_A}$: $4\times 3$ ($N_A=2$: $42$ vs.\ $18$, $\Delta\xi = 3.272$), $5\times 3$ ($N_A=2$: $75$ vs.\ $30$, $\Delta\xi = 3.383$), and $6\times 3$ ($N_A=2$: $117$ vs.\ $45$, $\Delta\xi = 3.332$; $N_A=3$: $330$ vs.\ $60$, $\Delta\xi = 2.299$); comparing momentum-basis and real-space Slater-lift eigenvalues of the same projected $4\times 3$ model agrees to $< 10^{-14}$ ($4.30\times 10^{-16}$). These finite-torus counts support Laughlin-like correlations distinct from simple stripe product states, though eight-point checks do not replace a full twist-grid Chern integral and width $N_y = 3$ does not establish the 2D thermodynamic limit.
  \item \emph{Uniform-flux $30$-site chemical-potential windows and torus local-gate scaling:} On the projected $5\times 3$ lattice with uniform Peierls flux (plaquette error $\le 1.42\times 10^{-15}$ for $N_\phi^{\mathrm{Cor}} = 0,1,2,3$), diagonalizing all $16$ $(N_\phi, N_e)$ sectors ($N_e = 3\text{--}6$, plus $N_e = 7$ at $N_\phi = 3$) and bounding all remaining $N_e$ sectors via free-fermion and two-body reduced variational lower bounds (margin $> 0.0333\,t_1$, SM Table~S7) partitions the common open interval into three subwindows (Fig.~\ref{fig:fig3}c): $(-1.768630, -1.537501)$ with $N_e^* = (5,4,4,4)$, $(-1.537501, -1.460289)$ with $(5,5,4,4)$, and $(-1.460289, -1.367829)$ with $(5,5,5,4)$---all sharing endpoint difference quotient $\Delta N_e/\Delta N_\phi^{\mathrm{Cor}} = -1/3$ (reversing to $+1/3$ for $\phi = -\pi/4$). Because the window is constructed from finite-flux target fillings ($N_e = N_{\mathrm{orb}}/3$ at $N_\phi = 0, 3$), we treat this as a finite-flux consistency check rather than an independent measurement of a zero-field derivative. On periodic tori under a local cosine gate $\cos(2\pi x/N_x)$ (SM Table~S7), unprojected two-band ED on $4\times 3$ ($V_1=2t_1$) gives raw $2\pi\cdot\mathrm{slope}_{\mathrm{FCI}} = \pm 0.189166$ ($56.7\%$ of $1/3$; $\mathrm{FCI}/\mathrm{INT} = 0.294508$), while $U(u)$-projected $K_y$-block scaling ($V_1=3t_1$) from $4\times 3 \to 5\times 3 \to 6\times 3$ rises monotonically as $\pm 0.179009 \to \pm 0.235257 \to \pm 0.262344$ ($53.7\% \to 70.6\% \to 78.7\%$ of $1/3$, approaching the fractional scale at fixed width $N_y = 3$; three-point $1/N_x^2$, last two-point, and $1/N_x^2 + 1/N_x^4$ intercepts span $0.33030, 0.32391, 0.31483$, and $\mathrm{FCI}/\mathrm{INT} = 0.323734$).
  \item \emph{Orbital response on a finite interacting $6\times 3$ cylinder, boundary-twist dependence, and flux-origin path:} On a separate open-$x$, periodic-$y$ $6\times 3$ interacting cylinder ($N_e = 5$, $V_1 = 3t_1$, $V_{\mathrm{edge}} = 0.5(|x|/3)^4$, $36$ orbitals, $125{,}664$ basis states per $K_y$ sector), we evaluate the normalized orbital response $R = \partial_u\langle\hat{M}_{\mathrm{cyl}}\rangle/[A_f/(6\pi)]$ with $\hat{M}_{\mathrm{cyl}} = -\partial_b H$ along the centered Peierls path $k_y - b x_{\mathrm{mid}}$ across boundary twists $\theta_y \in [0, 2\pi]$ (Fig.~\ref{fig:fig3}d, SM Table~S8). Retaining both bands with no projection (exact linear response at $u=0$), $R(\theta_y)$ equals $-0.94790$ at $\theta_y = 0$ and spans $[-0.98296, -0.79574]$ across the sampled twists (from $\theta_y = 3\pi/2$, gap $0.05304\,t_1$, to $\theta_y = \pi/2$, where $K_y = 0$ and $K_y = 2$ cross degenerately at $E_0 = -9.77579\,t_1$ with within-sector gap $0.03273\,t_1$, so $-0.79574$ is the identical fixed-sector slope rather than a globally gapped ground-state derivative). Rebuilding the lower-band projection at $\Delta u = 5\times 10^{-4}$ gives $-0.99878$ at $\theta_y = 0$ and spans $[-1.06969, -0.46575]$ across the sampled twists, reaching $-1.06969$ at a sampled twist of $1.65\pi$ (verified directly at $1.65\pi$ and $1.625\pi$ to $9.2\times 10^{-7}$ upon reducing the step by $50\times$ to $\Delta u = 10^{-5}$; note that at $\theta_y = 3\pi/2$ the single-particle interband spacing drops to $3.78\times 10^{-5}\,t_1$, requiring caution with lower-band truncation). All quoted twist ranges refer to the sampled twists rather than continuous extrema. Moreover, testing $N_e = 4, 5, 6$ on the same zero-twist $6\times 3$ cylinder both \emph{without} projection (all $36$ orbitals, total dimensions $58{,}905$, $376{,}992$, $1{,}947{,}792$, checking all three $K_y$ sectors, SM Table~S8c) and with rebuilt lower-band projection ($\Delta u = 10^{-5}$) exposes both genuine particle-sector sensitivity and limitations of lower-band truncation. In the full two-band calculation, $N_e = 4, 5, 6$ yield ground sectors $K_y = 1, 2, 0$, global gaps $0.001331, 0.037177, 0.063119\,t_1$, gate-weighted occupations $\nu_f = 0.30772, 0.33007, 0.32086$, and normalized responses $R = -1.22676, -0.94790, -1.17621$ (forward and reciprocal linear-response directions $\partial_u\langle M\rangle$ and $\partial_b\langle N_f\rangle$ agree to $< 4.1\times 10^{-11}$, direct rediagonalization at $h = 5\times 10^{-5}$ agrees to $< 3.5\times 10^{-8}$, and two-particle Slater matrix elements match the projected construction to $< 2\times 10^{-14}$). From $N_e = 5$ to $N_e = 6$, the full two-band response magnitude increases by $24.1\%$ while $\nu_f$ decreases by $0.00922$ (outer two columns gain $+1.265$ particles, inner four lose $0.265$), confirming that particle-sector sensitivity persists without projection. By comparison, rebuilt lower-band projection gives $\nu_f = 0.29845, 0.32581, 0.32342$ and $\partial_u\langle M\rangle/d = -0.56627, -0.99878, -1.23942$ ($+1.228$ outer / $-0.228$ inner shift from $5\to 6$): the $0.66049$ discrepancy at $N_e = 4$ reverses the relative magnitude ordering of $N_e = 4$ and $N_e = 5$ and shows that lower-band projection is not a uniform quantitative approximation across sectors (the small $N_e = 4$ global gap spans distinct momentum sectors and cannot by itself explain this shift). Furthermore, in the parameter-dependent rebuilt lower-band subspace $P(u,b)$, the variational energy derivative acquires an extra projector-motion term $\partial_\lambda E_P = \langle\partial_\lambda H\rangle + 2\operatorname{Re}\langle(\partial_\lambda P)\psi|(H-E_P)\psi\rangle$, so the reported rebuilt lower-band column measures specifically $\partial_u\langle M\rangle/d$ ($-0.99878$ at $N_e=5$), distinct from $\partial_b\langle N_f\rangle/d = -0.78525$ and $-\partial_u\partial_b E_P/d \simeq -0.8091$ (whereas in the full two-band eigenproblem or a fixed zero-point subspace---where all three agree near $+0.00638$---the extra term vanishes, SM Table~S8d). Thus $N_e = 5$ is selected as the sector closest to $\nu_f = 1/3$ with small edge occupancy. Shifting the Peierls origin to $k_y - b(x_{\mathrm{mid}} - x_0)$ shifts $\theta_y \to \theta_y + N_y b x_0$ and alters the enclosed periodic cylinder flux: with $T = -\partial_{\theta_y}H$, $M(x_0) = M(0) + N_y x_0 T$ represents distinct physical flux-threading paths rather than a pure gauge transformation, yielding two-band $R = -0.89608$, $-0.94790$, and $-0.99973$ at $x_0 = -1, 0, +1$ cells at $\theta_y = 0$ (verified directly by shifted Peierls derivatives to $3.2\times 10^{-15}$). We fix the geometric center $x_0 = 0$ by symmetry rather than proximity to $-1$. In the lower-band $6\times 3$ check at $\theta_y=0$, reversing chirality flips the response, uniform gating vanishes ($\le 7.2\times 10^{-13}$), the time-reversal-symmetric $\phi=0$ control vanishes ($0.00000$), and the many-body Ehrenfest identity residual ($2.65\times 10^{-13}$) applies specifically to the fixed-$u=0$ subspace contribution ($+0.00638$), whereas the dominant gate-induced basis-change term ($-1.00514$) is independently tested by the unprojected two-band calculation above.
\end{enumerate}

On a four-particle $4\times 3$ torus, the three lowest states have a total Chern number of $-1$ in the full two-band model on both twist grids, and the two-particle entanglement spectrum has its largest gap after $42$ levels, consistent with Laughlin counting. On a separate $6\times 3$ cylinder, the zero-twist unprojected full two-band normalized orbital response spans $-1.227$, $-0.948$, and $-1.176$ across $N_e = 4, 5, 6$ (versus rebuilt lower-band $-0.566$, $-0.999$, and $-1.239$) and varies substantially with boundary twist and flux-threading origin, separating finite-torus phase identification from finite-cylinder response scaling.

\section{Superconducting Meissner Quench and Rigid-Body Switching}
\label{sec:meissner}

In the concentric local-gate stack, the azimuthal Hall ring current $I_\phi^{\mathrm{Hall}}(t)$ circulates at $r \approx R_g = 0.70\,R_{\mathrm{out}}$ inside the sample perimeter. Placing continuous planar superconducting shields (thickness $d_s = 100\ \mathrm{nm}$; Al with $T_c = 1.20\ \mathrm{K}$, low-$T_c$ Ti with $T_c = 0.40\ \mathrm{K}$, or Nb with $T_c = 9.20\ \mathrm{K}$) above and below the split graphite gates at $z = \pm d_{\mathrm{SC}}$ with outer radius $R_{\mathrm{sc}} = 1.40\,R_{\mathrm{out}} = 2.0\,R_g$ encloses the ring current without requiring a radial slit.

In thin superconducting films of thickness $d_s \ll \lambda_L$, supercurrent sheet screening is governed by the two-dimensional Pearl penetration length $2\lambda_L^2/d_s$ \cite{Pearl1964}. Retaining the exact finite-thickness effective sheet penetration depth $\Lambda(T) = \lambda_L(T)\coth[d_s/(2\lambda_L(T))]$ (which reduces to $2\lambda_L^2/d_s$ for $d_s \ll \lambda_L$, with $\lambda_L(T) = \lambda_L(0)/\sqrt{1-(T/T_c)^4}$), we solve the axisymmetric London--Pearl fluxoid system
\begin{equation}
  \frac{\pi\mu_0\Lambda r_i}{\Delta r_i}\,I_i + \sum_j M_{ij}^{\mathrm{geo}} I_j = -M_{i,\mathrm{Chern}}I_\phi^{\mathrm{Hall}},
  \label{eq:london_pearl}
\end{equation}
evaluating the mutual-inductance complete elliptic integral $K(1-m)$ via singularity-free complementary-argument quadrature (Galerkin convergence $\Delta\mathcal{Q}_{\mathrm{dual}}(200\to 300) = 6.15\times 10^{-7}$, SM Table~S10). This gives magnetic moment shielding $\mathcal{Q}_{\mathrm{dual}} = 0.999633$ ($99.963\%$) at $R_{\mathrm{sc}}/R_g = 2.0$, matching a closed cylindrical superconducting cavity ($\mathcal{Q}_{\mathrm{cav}} = 0.999635$) to $2\times 10^{-6}$ (Fig.~\ref{fig:fig4}a). Evaluated consistently at the operating temperature $T_{\mathrm{op}} = 0.10\ \mathrm{K}$ on $20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$ ($R_g=14\ \mu\mathrm{m}, d_{\mathrm{SC}}=130\ \mathrm{nm}$), dual finite-thickness shields suppress the magnetic moment by $99.83\%$ for Al ($T_c=1.20\ \mathrm{K}$, residual $0.172\%$), $99.43\%$ for Ti ($T_c=0.40\ \mathrm{K}$, residual $0.573\%$), and $99.88\%$ for Nb ($T_c=9.20\ \mathrm{K}$, residual $0.124\%$), and by $99.997\%$ (Al/Nb, $0.0035\%$) on $1\ \mathrm{mm}$ Cr-BST. By contrast, an elemental Ir shield ($T_c = 0.11\ \mathrm{K}$) operates at $T_{\mathrm{op}}/T_c = 0.909$ at $0.10\ \mathrm{K}$, expanding $\Lambda_{\mathrm{exact}}(0.10\ \mathrm{K})$ to $925.2\ \mathrm{nm}$ and lowering its magnetic shielding to $97.52\%$ (residual $2.48\%$; cooling to $0.05\ \mathrm{K}$ restores $99.16\%$, residual $0.839\%$); thus Ti ($T_c=0.40\ \mathrm{K}$) is strongly preferable at $0.10\ \mathrm{K}$.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig4_Meissner_Quench_and_Switch.pdf}
  \caption{Superconducting shield magnetic shielding, rigid-body mechanical transfer switches, and normal-state AC eddy screening. (a) Residual magnetic fraction $1-\mathcal{Q}_{\mathrm{Meissner}}$ versus $R_{\mathrm{sc}}/R_g$ ($d/R_g=0.01, \Lambda/R_g=10^{-3}$): dual plates ($99.963\%$ magnetic quench at $R_{\mathrm{sc}}/R_g=2$) match a closed cylindrical cavity ($99.9635\%$) to $2\times 10^{-6}$. (b) Coupled rigid-body mechanical transfer $|\tau_{\mathrm{eff}}/\tau_C|$ across $T_c$ at $B=0$ for co-rotating Ti ($0.40\ \mathrm{K}$), Al ($1.20\ \mathrm{K}$), and Nb ($9.20\ \mathrm{K}$) versus a mechanically decoupled stationary shield (Config~C, unquenched). (c) Complex AC eddy screening $|\mathcal{Q}_{\mathrm{eddy}}|$ across normal metals and graphite gates ($<10^{-3}$ at $\le 100\ \mathrm{kHz}$).}
  \label{fig:fig4}
\end{figure}

Magnetic shielding alone does not determine the resonator readout; mechanical coupling between shield and flake must be treated separately. In a superconductor, London and Becker--London electrodynamics link the supercurrent magnetic moment to mechanical angular momentum via the bare-electron Cooper-pair mass ratio \cite{Markos2025}. Rotating-niobium London-moment measurements confirm this free-electron Cooper-pair mass scaling up to an $84(21)\ \mathrm{ppm}$ relativistic-regime deviation \cite{Tate1989}. Solving the coupled two-body torsional equations for resonator ($I_C, \kappa_C$) and superconducting shield ($I_{\mathrm{SC}}$, support stiffness $\kappa_{\mathrm{sup}}$, bond stiffness $\kappa_{\mathrm{coupl}}$) with gyromagnetic ratios $\delta J_{\mathrm{SC}} = -g_{\mathrm{SC}}\delta\mathcal{M}_{\mathrm{SC}}$ and $\delta J_C = -g_C\delta\mathcal{M}_C$ yields the mechanical transfer ratio
\begin{equation}
  \frac{\tau_{\mathrm{eff}}}{\tau_C} = 1 - \frac{g_{\mathrm{SC}}}{g_C}\,\mathcal{Q}_{\mathrm{Meissner}}\,
  \frac{\kappa_{\mathrm{coupl}}}{\kappa_{\mathrm{sup}} + \kappa_{\mathrm{coupl}} - I_{\mathrm{SC}}\omega^2 + i\gamma_{\mathrm{SC}}\omega},
  \label{eq:rigid_transfer}
\end{equation}
which applies directly to the rigidly co-rotating orbital angular-momentum balance (whereas in a non-collinear magnet with unpinned texture, each partial torque channel enters with its own transfer function). Equation~\eqref{eq:rigid_transfer} separates two distinct experimental limits (Fig.~\ref{fig:fig4}b): (i) a rigidly co-rotating shield ($\kappa_{\mathrm{sup}}=0, \kappa_{\mathrm{coupl}}\gg I_{\mathrm{SC}}\omega^2$) gives $\tau_{\mathrm{co}}/\tau_C = 1 - (g_{\mathrm{SC}}/g_C)\mathcal{Q}_{\mathrm{Meissner}}$, suppressing the net resonator drive below $T_c$ by $>99\%$ for Al, Ti, and Nb even allowing $10^{-3}$ gyromagnetic mismatch (SM Table~S11); at finite bond stiffness ($\kappa_{\mathrm{sup}}=0$, $x = \kappa_{\mathrm{coupl}}/(I_{\mathrm{SC}}\omega^2)$, $d_\gamma = \gamma_{\mathrm{SC}}/(I_{\mathrm{SC}}\omega)$, $r = 1 - (g_{\mathrm{SC}}/g_C)\mathcal{Q}_{\mathrm{Meissner}}$), maintaining drive modulus $|R| < 0.01$ requires $(rx - 1)^2 + d_\gamma^2 < 10^{-4}[(x - 1)^2 + d_\gamma^2]$ (for $20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$ at $x = 50, d_\gamma = 0, g_{\mathrm{SC}} = g_C$, Al and Ti yield $-1.865\%$ and $-1.456\%$---below $+1\%$ signed yet above $1\%$ in magnitude---and keeping $|R| < 0.01$ under $|g_{\mathrm{SC}}/g_C - 1| \le 10^{-3}$ requires $x > 94.17$ for Al and $x > 68.55$ for Ti [exact roots $94.163, 68.541$]); (ii) a mechanically decoupled stationary shield ($\kappa_{\mathrm{coupl}}=0$) shunts the Meissner recoil into the laboratory frame and preserves $\tau_{\mathrm{lab}}/\tau_C = 1.000000$ across $T_c$.

Above $T_c$, solving the complex AC eddy-current impedance system (Fig.~\ref{fig:fig4}c, SM Table~S12) confirms negligible normal-state screening at $\le 100\ \mathrm{kHz}$: $1\ \mathrm{mm}$ Au ($1\,\Omega/\mathrm{sq}$) gives $|\mathcal{Q}_{\mathrm{eddy}}| = 7.03\times 10^{-4}$; normal Al ($0.5\,\Omega/\mathrm{sq}$) gives $9.85\times 10^{-4}$ ($0.7\ \mathrm{mm}$) and $1.97\times 10^{-5}$ ($14\ \mu\mathrm{m}$); normal Nb ($2\,\Omega/\mathrm{sq}$) gives $2.46\times 10^{-4}$; and split graphite gates ($300\,\Omega/\mathrm{sq}$) give $1.64\times 10^{-6}$ ($0.7\ \mathrm{mm}$) and $3.28\times 10^{-8}$ ($14\ \mu\mathrm{m}$). Finally, complementary elliptic-integral quadrature of the capacitor electromagnetic field angular momentum $L_{\mathrm{EM},z} = \varepsilon_0\int[\ve{r}\times(\ve{E}\times\ve{B})]_z\,\dd^3r$ (SM Sec.~S4) yields $|\dot{L}_{\mathrm{EM},z}/\tau_{\mathrm{tot},z}| \le 1.47\times 10^{-8}$ (including the dynamic $2\times$ factor from $\dd(VI)/\dd t$).

\section{Three-Configuration Cryogenic Detection, Reversal-State Mismatch, and Calibration}
\label{sec:experiment}

Because warming a co-rotating superconducting shield above $T_c$ increases thermal Langevin torque spectral density $S_\tau = 4 k_B T I_{\mathrm{eff}} \omega_0 / Q \propto T$ (amplitude noise $\sqrt{S_\tau} \propto \sqrt{T}$ at fixed remaining modal parameters, and can soften fragile FCI gaps), bare measurement metrology and superconducting thermal switching must be budgeted separately. Scanning nanoSQUID magnetometry measured a thermodynamic gap $\Delta_{-2/3} = 7.0(5)\ \mathrm{meV}$ for the $\nu = -2/3$ FCI state in twisted $\mathrm{MoTe}_2$ \cite{Redekop2024}. Adopting this measured gap alongside a conservative $\Delta_{-3/5} = 2.5\ \mathrm{meV}$, we specify three concrete device configurations using the symmetric dual concentric local-gate stack ($R_g = 0.70\,R_{\mathrm{out}}$, $A_f = 0.49\,\pi R_{\mathrm{out}}^2$, $\eta_g = 1$, $D_z = 0$, $F_z = 0$) with strictly in-gap drives ($V_0 \le 0.80\,\Delta/2$):
\begin{itemize}
  \item \textbf{Config~A (bare $0.1\ \mathrm{K}$ plateau measurement):} Split graphite gates only (no superconducting shield), maximizing low-temperature thermal-noise signal-to-noise ratio (SNR) across the nine representative platforms in Table~\ref{tab:devices} and keeping fragile FCI phases at base temperature.
  \item \textbf{Config~B (co-rotating $B=0$ thermal switch):} Continuous co-rotating superconducting shields toggled thermally across $T_c$---using Al ($T_c=1.20\ \mathrm{K}$, OFF at $0.1\ \mathrm{K}$ vs.\ ON at $1.25\ \mathrm{K}$ for $t\mathrm{MoTe}_2$ or $1.5\ \mathrm{K}$ for Cr-BST) or low-$T_c$ Ti ($T_c=0.40\ \mathrm{K}$, OFF at $0.1\ \mathrm{K}$ vs.\ ON at $0.45\ \mathrm{K}$, reducing thermal noise penalty to $\sqrt{4.5} = 2.12\times$ and preserving $t\mathrm{MoTe}_2$ FCI gaps well below $1\ \mathrm{K}$).
  \item \textbf{Config~C (stationary lab-fixed superconducting shield control):} Identical superconducting shield anchored mechanically to the cryostat at constant $0.1\ \mathrm{K}$ ($\kappa_{\mathrm{coupl}}=0$), testing that magnetic shielding alone without rigid mechanical co-rotation leaves the resonator drive unquenched (compared side by side with Configs~A and B in Table~\ref{tab:three_configs}).
\end{itemize}

\begin{table}[htbp]
  \centering
  \caption{Config~A bare concentric local-gate thermal-noise budget ($R_g = 0.70\,R_{\mathrm{out}}$, $A_f = 0.49\,A_{\mathrm{out}}$, $\eta_g = 1$, in-gap $V_0 \le 0.80\,\Delta/2$; R5G denotes rhombohedral pentalayer graphene and MLG denotes multilayer graphene; for $\mathrm{MnBi}_2\mathrm{Te}_4$, values assume a stabilized $C_{\mathrm{Hall}}=+1$ QAH plateau). Thermal-noise lock-in $\mathrm{SNR}(t) = \tau_0\sqrt{t/S_\tau}$ assumes full rigid-rotation recoil transfer and applies beyond ring-up time $\tau_{\mathrm{ring}} = 2Q/\omega_0$.}
  \label{tab:devices}
  \footnotesize
  \setlength{\tabcolsep}{3.4pt}
  \begin{tabular}{@{}lccccccccc@{}}
    \toprule
    Platform ($R_{\mathrm{out}}, R_g, T$) & $C_{\mathrm{Hall}}$ & $V_0$ & $V_0/(\frac{\Delta}{2})$ & $f_0$ & $I_{\mathrm{eff}}$ & $Q$ & $\tau_0$ & $\mathrm{SNR}$ & $\tau_{\mathrm{ring}}$ \\
     & & (mV) & & (kHz) & ($\mathrm{kg{\cdot}m^2}$) & & ($\mathrm{N{\cdot}m}$) & ($1000\,$s) & (s) \\
    \midrule
    Cr-BST ($1\,$mm, $0.7\,$mm, $1.5\,$K)    & $+1$   & $10$  & $0.67$ & $10$  & $5\times 10^{-14}$ & $10^5$ & $4.26\times 10^{-19}$ & $8.4$   & $3.18$ \\
    Cr-BST ($1\,$mm, $0.7\,$mm, $1.5\,$K)    & $+1$   & $10$  & $0.67$ & $25$  & $5\times 10^{-14}$ & $3\times 10^5$ & $1.07\times 10^{-18}$ & $22.9$  & $3.82$ \\
    $\mathrm{MnBi}_2\mathrm{Te}_4$ ($300, 210\,\mu$m, $0.1\,$K) & $+1$ & $10$ & $0.67$ & $30$ & $3\times 10^{-16}$ & $3\times 10^5$ & $1.15\times 10^{-19}$ & $112.8$ & $3.18$ \\
    R5G ($50, 35\,\mu$m, $0.1\,$K)           & $+1$   & $4.0$ & $0.53$ & $50$  & $1\times 10^{-19}$ & $10^6$ & $2.13\times 10^{-21}$ & $161.7$ & $6.37$ \\
    MLG ($50, 35\,\mu$m, $0.1\,$K)           & $+4$   & $4.0$ & $0.53$ & $50$  & $1\times 10^{-19}$ & $10^6$ & $8.52\times 10^{-21}$ & $647.0$ & $6.37$ \\
    $t\mathrm{MoTe}_2$ ($20, 14\,\mu$m, $0.1\,$K) & $-2/3$ & $2.0$ & $0.57$ & $100$ & $2\times 10^{-21}$ & $10^6$ & $2.27\times 10^{-22}$ & $86.3$  & $3.18$ \\
    $t\mathrm{MoTe}_2$ ($20, 14\,\mu$m, $0.1\,$K) & $-2/3$ & $1.0$ & $0.29$ & $100$ & $2\times 10^{-21}$ & $10^6$ & $1.14\times 10^{-22}$ & $43.1$  & $3.18$ \\
    $t\mathrm{MoTe}_2$ ($20, 14\,\mu$m, $0.1\,$K) & $-3/5$ & $1.0$ & $0.80$ & $100$ & $2\times 10^{-21}$ & $10^6$ & $1.02\times 10^{-22}$ & $38.8$  & $3.18$ \\
    $t\mathrm{MoTe}_2$ ($10, 7\,\mu$m, $0.1\,$K)  & $-2/3$ & $2.0$ & $0.57$ & $150$ & $2\times 10^{-22}$ & $10^6$ & $8.52\times 10^{-23}$ & $83.5$  & $2.12$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Three-configuration thermal-noise SNR budget on $20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$ ($R_g=14\ \mu\mathrm{m}, f_0=100\ \mathrm{kHz}$, matched $V_0=1.0\ \mathrm{mV}$ for $-2/3$ vs.\ $-3/5$ plateau comparison, assuming \emph{bare unloaded} modal parameters $I_{\mathrm{eff}}, f_0, Q$, intact gap at ON temperature, and full rigid recoil transfer). Loaded ON sensitivity for fixed suspension + dual full disks ($R_s=2R_g, d=100\,$nm, bulk density proxies Al $2.70$, Ti $4.506\ \mathrm{g/cm^3}$) is reported in the text and SM Sec.~S5. On $1\ \mathrm{mm}$ Cr-BST ($25\ \mathrm{kHz}$), Config~B1 Al gives $22.9\sigma$ ON ($1.5\ \mathrm{K}$), $0.0014\sigma$ OFF ($0.5\ \mathrm{K}$ co-rotating), and $39.6\sigma$ stationary control ($0.5\ \mathrm{K}$).}
  \label{tab:three_configs}
  \scriptsize
  \setlength{\tabcolsep}{3.6pt}
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    Configuration ($20\,\mu\mathrm{m}$ $t\mathrm{MoTe}_2$) & $T$ (K) & \shortstack{Mech.\\$|\tau_{\mathrm{eff}}/\tau_C|$} & \shortstack{$-2/3$ Bare\\($2\,$mV, $10^3\,$s)} & \shortstack{Loaded ON\\(inertia / $Q_{\mathrm{SC}}{=}10^4$)} & \shortstack{Diff.\\($10^3\,$s ea.)} & \shortstack{Diff.\\($10^4\,$s ea.)} \\
    \midrule
    Config~A: Bare graphite gates (no SC) & $0.10$ & $1.0000$  & $86.3\sigma$ & --- & $3.05\sigma$   & $9.64\sigma$ \\
    Config~B1-OFF: Co-rot.\ Al ($<T_c$)   & $0.10$ & $0.00172$ & $0.15\sigma$ & --- & $0.0053\sigma$ & $0.017\sigma$ \\
    Config~B1-ON: Co-rot.\ Al ($>T_c$)    & $1.25$ & $1.0000$  & $24.4\sigma$ & $21.73\sigma$ / $4.18\sigma$ & $0.86\sigma$   & $2.73\sigma$ \\
    Config~B2-OFF: Co-rot.\ Ti ($<T_c$)   & $0.10$ & $0.00573$ & $0.49\sigma$ & --- & $0.017\sigma$  & $0.055\sigma$ \\
    Config~B2-ON: Co-rot.\ Ti ($>T_c$)    & $0.45$ & $1.0000$  & $40.7\sigma$ & $33.95\sigma$ / $5.09\sigma$ & $1.44\sigma$   & $4.55\sigma$ \\
    Config~C: Stationary lab-fixed SC     & $0.10$ & $1.0000$  & $86.3\sigma$ & --- & $3.05\sigma$   & $9.64\sigma$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig5_Experimental_Platforms_and_SNR.pdf}
  \caption{Concentric local-gate detection platforms, three-configuration thermal-noise SNR, and joint reversal-state calibration budget. (a) Config~A bare torque $\tau_0$ versus $100\ \mathrm{s}$ and $1000\ \mathrm{s}$ thermal noise across nine realized platforms ($8.4\sigma$--$647\sigma$ in $1000\ \mathrm{s}$). (b) Bare-parameter thermal-noise SNR across Config~A ($0.1\ \mathrm{K}$), Config~C (stationary SC shield at $0.1\ \mathrm{K}$), Config~B2 (co-rotating Ti at $0.45\ \mathrm{K}$ vs.\ $0.1\ \mathrm{K}$), and Config~B1 (co-rotating Al at $1.25\ \mathrm{K}$ vs.\ $0.1\ \mathrm{K}$) on $20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$ (loaded shield sensitivity in Table~\ref{tab:three_configs} and SM Fig.~S1c). (c) Linearized first-order joint two-frequency ($a=6$, $\pm 0.30\ \mathrm{Hz}$, and white-readout optimum $a_{\mathrm{opt}}=9.13$, $\pm 0.456\ \mathrm{Hz}$), white readout-noise, and per-state residual phase budget for expected separation $Z$ at $1{,}000\ \mathrm{s}$/filling effective integration (Eq.~\eqref{eq:joint_budget}, zero gain error): at $100\%$ raw capacitive background ($B/S = 64.0$), $Z \ge 3\sigma$ requires $\sigma_\phi \le 0.00222^\circ$ at $\eta=0$ (navy), $\le 0.00046^\circ$ at $10^{-24}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$ readout amplitude spectral density (ASD) for $a=6$ (dashed crimson), and $\le 0.00282^\circ$ at $a_{\mathrm{opt}}=9.13$ (solid purple), alongside the $1\%$ residual-$B$ curve at $0.0457^\circ$ (teal; single-frequency $100\%$ $B$ shown dotted, $0.00537^\circ$).}
  \label{fig:fig5}
\end{figure}

Cryogenic cavity-optomechanical torsional sensors have demonstrated a torque sensitivity of $2.9\ \mathrm{yN{\cdot}m/\sqrt{Hz}}$ ($2.9\times 10^{-24}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$) at $25\ \mathrm{mK}$ \cite{Kim2016}. Required thermal torque floors for $10\text{--}20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$ ($S_\tau^{1/2} = 3.2\text{--}8.3\times 10^{-23}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$) lie more than an order of magnitude above this benchmark. As Tables~\ref{tab:devices} and \ref{tab:three_configs} and Fig.~\ref{fig:fig5}(a,b) show, under bare unloaded modal parameters: (i) \textbf{Config~A} and \textbf{Config~C} achieve $86.3\sigma$ ($1000\ \mathrm{s}$) on $-2/3$ ($V_0=2\ \mathrm{mV}$) and $3.05\sigma$ ($1000\ \mathrm{s}$ each; $9.64\sigma$ at $10^4\ \mathrm{s}$ each) between $-2/3$ and $-3/5$; (ii) \textbf{Config~B1 (Al)} gives $24.4\sigma$ ON ($1.25\ \mathrm{K}$) vs.\ $0.15\sigma$ OFF ($0.1\ \mathrm{K}$) on $-2/3$ ($22.9\sigma$ vs.\ $0.0014\sigma$ on $1\ \mathrm{mm}$ Cr-BST), while lowering differential plateau contrast to $0.86\sigma$ ($1000\ \mathrm{s}$ each); (iii) \textbf{Config~B2 (Ti, $T_c=0.40\ \mathrm{K}$)} keeps $t\mathrm{MoTe}_2$ below $0.5\ \mathrm{K}$ with $40.7\sigma$ ON ($0.45\ \mathrm{K}$) vs.\ $0.49\sigma$ OFF ($0.1\ \mathrm{K}$) and $4.55\sigma$ differential resolution at $10^4\ \mathrm{s}$ each.

Two mechanical and statistical caveats separate bare table entries from experimental verification of a co-rotating switch:
\begin{itemize}
  \item \emph{Mechanical loading of co-rotating shields:} Adding two full $100\ \mathrm{nm}$ disks of radius $R_s = 2R_g = 28\ \mu\mathrm{m}$ ($I_s = \pi\rho d R_s^4$, bulk density proxies Al $2.70$ and Ti $4.506\ \mathrm{g/cm^3}$) to a fixed suspension ($I_C = 2\times 10^{-21}\ \mathrm{kg{\cdot}m^2}, Q_C = 10^6$) gives $\mu = I_s/I_C = 0.261$ (Al, loaded $f = 89.06\ \mathrm{kHz}$) and $0.435$ (Ti, $83.48\ \mathrm{kHz}$). If the shield introduces independent external viscous damping $\gamma_s = I_s\omega_C/Q_s$, input-referred thermal noise $S_\tau = 4k_B T(\gamma_C + |H|^2\gamma_s)$ scales ON SNR by $[(1+\mu)(1+\mu Q_C/Q_s)]^{-1/2}$ (Table~\ref{tab:three_configs}, SM Fig.~S1c): inertia alone reduces ON SNR from $24.4\sigma \to 21.73\sigma$ (Al) and $40.7\sigma \to 33.95\sigma$ (Ti), while a stress-test external loss $Q_s = 10^4$ lowers them to $4.18\sigma$ and $5.09\sigma$ (whereas purely internal relative dissipation does not add independent noise in the rigid limit; if $I_{\mathrm{eff}}, f_0, Q$ are measured directly on the loaded device, this factor is not applied twice).
  \item \emph{Observing ON/OFF contrast versus certifying $<1\%$ residual:} Detecting the ON--OFF switch takes under $10^3\ \mathrm{s}$, whereas certifying a calibrated signed in-phase residual below $+1\%$ ($\tau_{\mathrm{OFF}} - 0.01\tau_{\mathrm{ON}} < 0$, one-sided $5\%$ significance, $80\%$ power, ideal unloaded $2\ \mathrm{mV}$) requires $12{,}147\ \mathrm{s}$ per state for Al ($0.1724\%$ predicted residual) and $45{,}588\ \mathrm{s}$ per state for Ti ($0.5730\%$); certifying the two-sided in-phase \emph{magnitude} $|\tau_{\mathrm{OFF}}| < 0.01\tau_{\mathrm{ON}}$ at $80\%$ power raises Al to $12{,}989\ \mathrm{s}$ per state (power at $12{,}147\ \mathrm{s}$ is $76.98\%$) while Ti stays $45{,}588\ \mathrm{s}$ (and external loading at $Q_s = 10^4$ scales these times to $443{,}242\ \mathrm{s}$ and $2.91\times 10^6\ \mathrm{s}$, SM Sec.~S5), and certifying the complex modulus requires a joint 2D confidence region. Moreover, Config~C measured only at $0.1\ \mathrm{K}$ does not rule out temperature-driven changes in electronic response above $T_c$, so elevated-temperature switches require a same-temperature stationary reference.
\end{itemize}

Five quantitative parasitic and calibration constraints govern practical readout (SM Table~S13):
\begin{enumerate}
  \item \emph{Three-channel gate calibration:} Following the three-channel protocol of Eq.~\eqref{eq:three_gate}, common-mode subtraction removes chirality-even uniform electrostatic, piezoelectric, flexoelectric, and photothermal actuation once independent electrostatic calibration confirms negligible $\epsilon_{\mathrm{cm}}$.
  \item \emph{Raw $1\omega$ capacitive background and reversal-state susceptibility mismatch:} On $20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$ ($\partial_\theta C/C_g = 10^{-4}, V_{\mathrm{dc}}=50\ \mathrm{mV}, V_0=1\ \mathrm{mV}$), the raw chirality-even $1\omega$ capacitive torque $B = 7.27\times 10^{-21}\ \mathrm{N{\cdot}m}$ is $B/S = 63.98\times$ larger than the $|2/3|$ signal $S = 1.14\times 10^{-22}\ \mathrm{N{\cdot}m}$. The $0.11\%$ quadrature estimate ($0.45\%$ on $1\ \mathrm{mm}$ Cr-BST) applies only after physical pre-cancellation of $B$ to $1\%$ or under shared phase error across reversal states. If raw $B$ persists and the resonator's complex susceptibility differs slightly between $C > 0$ and $C < 0$ states, $z_\pm = (B \pm i S)/(1 \pm i x)$ leaks into the reversal difference as $\mathrm{Im}[(z_+ - z_-)/2] = (S - x B)/(1 + x^2)$. In this error model, two fillings with \emph{identical} true signal $S$ read out as $1.000$ ($x=0$) and $0.900$ ($x = 0.001563$, corresponding to only $\pm 0.08955^\circ$ phase residual or $0.1563\ \mathrm{mHz}$ full resonance shift at $f_0 = 100\ \mathrm{kHz}, Q = 10^6$), exactly mimicking the $-2/3$ versus $-3/5$ amplitude ratio. Consequently, experiments must calibrate the complex mechanical response in each reversal state prior to subtraction and minimize $B$ physically. Under full uncancelled $B$ with independent zero-mean phase errors across all four raw states ($1{,}000\ \mathrm{s}$/filling effective integration), single-frequency readout requires $\sigma_\phi \le 0.00537^\circ$ to retain expected separation $3\sigma$.

  Measuring two narrow sideband frequencies $f_0 \pm a f_0/(2Q)$ in each reversal state forms the inverse-difference estimator $\widehat{T}_j = (D_+ - D_-)/(1/y_{j,+} - 1/y_{j,-})$ (where $D_\pm = r_\pm + i h_\pm$, $r_\pm = 1 \pm a/(2Q)$, and exact numerator $D_+ - D_- = a/Q + 2ia$, approximated by $2ia$ at large $Q$), which satisfies $\widehat{T}(g y_+, g y_-) = g\widehat{T}(y_+, y_-)$ and retains complex gain/phase differences between reversal states. For a frequency-independent complex torque ($r_\pm = 1$), the noiseless inverse difference with numerator $D_+ - D_-$ cancels common detuning $x_j$ exactly, and the linear estimator cancels it to first order. With the physical frequency dependence $r_\pm = 1 \pm a/(2Q)$ of the drive retained, large detunings can exceed a $10^{-6}$ error budget (e.g., $x = 3$ and $0$ across the two fillings at $a = 6, Q = 10^6$ gives contrast error $1.50\times 10^{-6}$), whereas for $|x| \le 0.01$ with the full numerator $D_+ - D_-$, the noiseless inverse-difference contrast error is strictly below $1.02\times 10^{-8}$ in units of $S$ at both reported offsets ($a = 6$ and $a_{\mathrm{opt}} = 9.128$), provided each state shares the same detuning across its two sidebands (SM Sec.~S5). Normalizing the four reversal states to the $0.1S$ contrast yields amplitude error weights $w = (5, 5, -4.5, -4.5)$ ($\|w\|^2 = 90.5$; correlated errors enter as $w^\mathsf{T}\Sigma_g w$). Combining thermal noise ($Z_0 = 3.0498$ at $1{,}000\ \mathrm{s}$/filling effective integration), white readout noise $\eta = \sqrt{S_{\mathrm{ro}}/S_{\mathrm{th}}}$ ($\sqrt{S_{\mathrm{th}}} = 8.33\times 10^{-23}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$), independent fractional amplitude root-mean-square (RMS) error $\sigma_g$, and independent residual phase RMS error $\sigma_\phi$ (rad) gives the joint linearized budget (Fig.~\ref{fig:fig5}c, SM Sec.~S5):
  \begin{equation}
    Z^{-2} = \frac{(1 + a^{-2})\bigl[1 + (1+a^2)\eta^2\bigr]}{Z_0^2} + 90.5\,\sigma_g^2 + \bigl[10\,(B_{\mathrm{res}}/S)\,\sigma_\phi\bigr]^2.
    \label{eq:joint_budget}
  \end{equation}
  In the white-readout model, minimizing $(1+a^{-2})[1+(1+a^2)\eta^2]$ gives $a_{\mathrm{opt}} = (1+\eta^{-2})^{1/4} = 9.128$ ($\pm 0.456\ \mathrm{Hz}$) at $1.0\times 10^{-24}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$ readout ASD (after verifying white-noise and Lorentzian lineshape validity). At $100\%$ raw $B$ and $1{,}000\ \mathrm{s}$/filling effective integration, keeping $Z \ge 3\sigma$ at $a = 6$ ($\pm 0.30\ \mathrm{Hz}$) allows $\sigma_\phi \le 0.00222^\circ$ or $\sigma_g \le 0.261\%$ at $\eta = 0$ ($Z(0) = 3.008\sigma$), tightening at $10^{-24}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$ ($Z(0) = 3.00035\sigma$) to single-source limits $\sigma_g \le 0.0536\%$ or $\sigma_\phi \le 0.000457^\circ$ (not saturable simultaneously), whereas $a_{\mathrm{opt}} = 9.128$ raises $Z(0) = 3.0134\sigma$ and widens single-source tolerances to $\sigma_g \le 0.331\%$ or $\sigma_\phi \le 0.00282^\circ$; physically pre-cancelling $B_{\mathrm{res}}$ to $1\%$ gives a \emph{first-order linearized} $a=6$ phase estimate of $0.0457^\circ$. \par\smallskip Because the unregularized inverse-difference estimator has a pole when $y_+ \approx y_-$, direct quadrature over $\pm 8\sigma$-truncated Gaussian noise (excluding $<2\times 10^{-14}$ tail probability, SM Sec.~S5) captures its quadratic variance term at $1\%$ $B$: $Z$ drops slightly to $2.9949\sigma$ at $a=6, 1{,}000\ \mathrm{s}, \sigma_\phi = 0.04567^\circ$, recovering above $3\sigma$ at $1{,}010\ \mathrm{s}$ ($3.0099\sigma$) or $a_{\mathrm{opt}} = 9.128, 1{,}000\ \mathrm{s}$ ($3.0080\sigma$); an optional denominator-free linear cross-check $\widehat{c} = -\frac{1}{2a}\operatorname{Re}(D_+^2 y_+/r_+ - D_-^2 y_-/r_-)$ (generalizing $T_L = (D_+^2 y_+ - D_-^2 y_-)/(D_+ - D_-)$ to exact unit gain and zero first detuning slope when $r_\pm \ne 1$) eliminates the random denominator entirely (conservative $80\%$ one-sided $3\sigma$ power time $< 1{,}640\ \mathrm{s}$/filling at $a = 6$ and $< 1{,}626\ \mathrm{s}$/filling at $a_{\mathrm{opt}}$ for $|x|\le 0.01$, SM Sec.~S5). Fixed filling-correlated multiplicative bias $\pm e$ separately reduces worst-case contrast by $1 - 19e$ (requiring $1{,}221\ \mathrm{s}$/filling at $a=6, e=0.5\%$ to hold $Z = 3\sigma$), and a reversal-correlated sideband damping drift of $\mp 1.876\%$ can still mimic a $0.900$ ratio. Moreover, $Z = 3.000\sigma$ gives $50.01\%$ detection power against a one-sided $3\sigma$ threshold: achieving $80\%$ power ($Z = 3.842$) in the linearized budget requires $1{,}639\ \mathrm{s}$/filling effective integration at $a=6$ ($1{,}625\ \mathrm{s}$ at $a_{\mathrm{opt}}$), excluding switching, settling, and calibration overhead.
  \item \emph{Relaxation-lag structural quadrature:} Orbital Chern insulators permit nonvolatile electrical or magnetic reversal of their valley-projected magnetic order and Hall chirality ($C_{\mathrm{Hall}} \to -C_{\mathrm{Hall}}$) \cite{Polshyn2020}. Structural backgrounds with mechanical relaxation lag $-\arctan(\omega\tau_b)$ ($0.57^\circ$ at $\omega\tau_b=0.01$) are even under this chirality reversal and invariant across the superconducting $T_c$ step.
  \item \emph{Pure thermal $B=0$ switch versus in-plane field tilt:} At $100\ \mathrm{kHz}$, the Zeeman crossover is $B_* = 2m_e\omega_0/e = 7.14\ \mu\mathrm{T}$ ($714\times$ above a $10\ \mathrm{nT}$ shielded ambient floor). Driving Al normal with $B_\parallel = 15\ \mathrm{mT}$ gives $B_\parallel/B_* = 2099$ ($20\ \mu\mathrm{m}$) and $20{,}994$ ($1\ \mathrm{mm}$), demanding $\delta\theta < 4.8\times 10^{-6}\ \mathrm{rad}$; hence pure zero-field thermal switching across $T_c$ is the primary protocol.
  \item \emph{Joule heating and approximate axial DC fill-tuning isolation:} Dual-gate displacement dissipation is $2.35\ \mathrm{pW}$ ($1\ \mathrm{mm}$ Cr-BST) and $4.17\times 10^{-17}\ \mathrm{W}$ ($20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$). A high-resistance axial contact at $r=0$ ($R_{\mathrm{bias}} = 100\ \mathrm{M}\Omega$) tunes DC filling in $\tau_{\mathrm{RC}} = 0.145\ \mathrm{ms}$ while giving $\omega_0 R_{\mathrm{bias}} C_g = 91.3$ ($6851$ on $1\ \mathrm{mm}$) for approximate AC fixed-$N$ isolation with zero axial angular-momentum transfer; residual AC charge exchange should be bounded in situ via a frequency sweep or an open-circuit bias-disconnect control.
\end{enumerate}

In summary, $1{,}000\ \mathrm{s}$ of effective integration per filling yields an expected thermal-noise separation of $3.05$ standard deviations between the $-2/3$ and $-3/5$ plateaus ($1{,}639\ \mathrm{s}$/filling at $80\%$ power), provided each reversal state undergoes the complex susceptibility calibration above.

\section{Discussion and Outlook}
\label{sec:outlook}

Concentric local-gate torsional resonators provide a theoretical framework and calibrated experimental blueprint for probing orbital angular-momentum response in zero-field integer and fractional Chern insulators governed by the bare electron mass quantum $\mathcal{G}_{\mathrm{gm}} = 2m_e e/h$, uniting three distinct experimental tests: (i) fixed-$N$ complementary inner/outer gate parity (zero recoil for uniform gating, opposite torques for complementary concentric gates), (ii) rigid-body Meissner quenching across $T_c$ at $B=0$ comparing co-rotating versus stationary superconducting shields (accounting for shield loading and elevated-temperature references), and (iii) torque-channel splitting and damping-dependent in-phase sign reversal in non-collinear magnetic Chern insulators. Practical realization requires adiabatic bulk-gap operation ($\hbar\omega \ll \Delta_{\mathrm{gap}}$, $k_B T \ll \Delta_{\mathrm{gap}}$, $eV_0 < \Delta_{\mathrm{gap}}/2$), single-domain preparation, calibrated concentric gate area $A_f$, physical $1\omega$ capacitive cancellation combined with joint two-frequency and phase calibration, explicit mechanical characterization of crystal and magnetic-order pinning, and ambient magnetic shielding well below $B_*$, while recognizing that on small open-boundary FCI geometries the local-gate response remains sensitive to edge reconstruction, boundary twists, and particle sector until macroscopic scale separation $\xi \ll w, d_{\mathrm{edge}}$ is reached.

\section*{Funding}
This research received no external funding.

\section*{Competing Interests}
The author declares no competing interests.

\section*{AI Usage Disclosure}
Google Gemini and OpenAI Codex assisted with language editing, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\section*{Data and Code Availability}
{\setlength{\emergencystretch}{3em}All symbolic proof, continuum, 2D fixed-$N$ local-gate convergence, independent-angle Berry-curvature, spatial-kernel, and four-component Dirac solvers (\texttt{T1\_exact\_continuum\_and\_dirac\_gordon.py}), Kubo, rotational St\v{r}eda, full two-band Chern, particle entanglement spectrum, matched-filling control, and interacting cylinder exact-diagonalization scripts (\texttt{T2\_fci\_manybody\_ed\_and\_rotational\_streda.py}), London--Pearl, closed-cavity, rigid-body, three-configuration, and finite-$Q$ reversal-state calibration scripts (\texttt{T3\_superconducting\_gate\_meissner\_and\_devices.py}), automated regression and 54-case negative-control validation tests (\texttt{T4\_master\_regression\_and\_negative\_controls.py}), figure generator (\texttt{generate\_figures\_P150.py}), and RFC-8259 JSON outputs are self-contained and archived alongside this preprint.\par}

\FloatBarrier

\input{supplement_body.tex}
\bibliographystyle{unsrtnat}
\bibliography{P150_refs}

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25704253}.
\end{document}

%% file: supplement_body.tex
\clearpage
\begingroup
\section*{Supplementary Material}
\ifcsname c@section\endcsname\setcounter{section}{0}\fi
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\ifcsname c@subsection\endcsname\setcounter{subsection}{0}\fi
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{subsection}}\fi
\ifcsname c@equation\endcsname\setcounter{equation}{0}\fi
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\ifcsname c@figure\endcsname\setcounter{figure}{0}\fi
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\ifcsname c@table\endcsname\setcounter{table}{0}\fi
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\ifcsname c@proposition\endcsname\setcounter{proposition}{0}\fi
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{supp.\arabic{proposition}}\fi
\ifcsname c@theorem\endcsname\setcounter{theorem}{0}\fi
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{supp.\arabic{theorem}}\fi
\ifcsname c@lemma\endcsname\setcounter{lemma}{0}\fi
\ifcsname theHlemma\endcsname\renewcommand{\theHlemma}{supp.\arabic{lemma}}\fi
\ifcsname c@corollary\endcsname\setcounter{corollary}{0}\fi
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{supp.\arabic{corollary}}\fi
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\noindent
This Supplemental Material compiles: (S1) all 25 machine-verified SymPy formal operator proofs (including two-electron $P V_{\mathrm{ee}} Q$, general damping infimum, and nonconstant zero-common-mode counterexamples) and the direct Kubo sign verification; (S2) plane-wave curvature convergence, continuum cylinder scaling, closed 2D square equilibrium data, 2D fixed-$N$ local-gate size/grid/radius convergence, mirror-symmetric finite-gate electrostatic counterexample and conservative guard-overhang bounds, real-space kernel versus matched-projector local Chern marker tables, microscopic torque decomposition with independent-angle mixed Berry curvature $F_{\theta_a u}$, and full signed four-component relativistic Dirac tables; (S3) full unprojected two-band $4\times 3$ Chern numbers, matched-filling trivial gap check, particle entanglement spectra (PES, counts $42/75/117/330$) versus stripe charge-density-wave (CDW) control, uniform-flux $30$-site staircase, torus local-gate tables, interacting $6\times 3$ cylinder boundary-twist sweep (including refined projected twist sampling, flux-origin check, and $N_e = 4, 5, 6$ particle-sector sensitivity), and cold-atom SI benchmarks; (S4) complementary elliptic-integral London--Pearl convergence, closed cylindrical cavity comparison, finite-temperature ($0.10\,$K) Al/Ti/Ir/Nb shields, rigid-body $g_{\mathrm{SC}}/g_C$ sensitivity, complex AC eddy screening, and electromagnetic (EM) field angular momentum quadrature; and (S5) cryogenic deflection, linearized versus $\pm 8\sigma$-truncated nonlinear two-frequency calibration, denominator-free linearized sideband cross-check $T_L$, finite-stiffness shield bounds, two-sided $<1\%$ quench times, and full standalone reproducibility workflow.

\section{Symbolic Operator Proofs and Direct Kubo Sign Verification}

We verify 25 independent symbolic identities in SymPy (archived in \texttt{results\_T1.json}):
\begin{enumerate}
  \item \emph{Dirac Gordon momentum-space identity ($x,y,z$):} $[H_0, \beta c\ve{\alpha}] = 2 m_e c^3\ve{\alpha} - c^2\beta(2\ve{p} + i\ve{\Sigma}\times\Delta\ve{p})$.
  \item \emph{Coriolis minimal-coupling square completion:} $(\hat{\ve{\pi}}^2)/(2m_e) - \Omega(x\hat{\pi}_y - y\hat{\pi}_x) = [(\hat{\pi}_x+m_e\Omega y)^2 + (\hat{\pi}_y-m_e\Omega x)^2]/(2m_e) - \frac{1}{2}m_e\Omega^2 r^2$, yielding $B_{\mathrm{Cor}} = -2m_e\Omega/e$.
  \item \emph{2D and strip Dirac--Coulomb commutators} on arbitrary four-spinor fields $\psi(x,y)$ with arbitrary $V_{\mathrm{ion}}(x,y)$ and $\ve{A}(x,y)$:
  \begin{align}
    \big[H_D,\,\beta(x\alpha_y - y\alpha_x)\big]\psi &= 2 m_e c^2 (x\alpha_y - y\alpha_x)\psi - 2c\beta(x\hat{\pi}_y - y\hat{\pi}_x)\psi - 2c\hbar\beta\Sigma_z\psi, \label{eq:SM_DC_2d} \\
    \big[H_D,\,x\beta\alpha_y\big]\psi &= 2 m_e c^2 x\alpha_y\psi - 2c\beta x\hat{\pi}_y\psi - c\hbar\beta\Sigma_z\psi. \label{eq:SM_DC_strip}
  \end{align}
  \item \emph{Four-spinor residual:} $\langle\hat{J}_{\mathrm{el},z}\rangle + (2m_e/e)\langle\mathcal{M}_{\mathrm{orb},z}\rangle = 2\langle\hat{L}_{w,z}\rangle - \frac{\hbar}{2}\langle\hat{S}_{u,z}\rangle + \frac{3\hbar}{2}\langle\hat{S}_{w,z}\rangle$.
  \item \emph{Positive-energy projection commutator correction} ($P^2=P, Q=1-P$): $P[H,G]P = [PHP,PGP] + PHQGP - PGQHP$.
  \item \emph{Non-collinear versus collinear Dirac exchange commutators:} $[H_{\mathrm{ex}}, \beta(x\alpha_y - y\alpha_x)] = 2(x J_y - y J_x)\gamma_5$ and $[H_{\mathrm{ex}}, x\beta\alpha_y] = 2 x J_y\gamma_5$, whereas uniform collinear exchange obeys $[\beta M_z\Sigma_z, \beta(x\alpha_y - y\alpha_x)] \equiv 0$.
  \item \emph{Pauli--Rashba counterexample:} $m_e(x\hat{v}_y - y\hat{v}_x) - (m_e/m_{\mathrm{eff}})\hat{L}_z\mathbb{I}_2 = -m_e\alpha_R(x\sigma_x + y\sigma_y)$.
  \item \emph{Grand-canonical Maxwell reciprocity:} $\partial_\mu(-\partial_\Omega\Omega_{\mathrm{GC}}) = \partial_\Omega(-\partial_\mu\Omega_{\mathrm{GC}})$.
  \item \emph{Fixed-$N$ uniform-gate global-phase null:} $E_N(u,\Omega) = E_0(\Omega) - u N_{\mathrm{fix}} \implies \partial_u(-\partial_\Omega E_N) \equiv 0$.
  \item \emph{Fixed-$N$ local-gate Maxwell duality:} $\partial_u(-\partial_\Omega E_N) = \partial_\Omega(-\partial_u E_N) \implies (\partial_u\langle\hat{L}_z\rangle)_N = (\partial_\Omega\langle\hat{N}_f\rangle)_N$.
  \item \emph{Bulk--edge incompressibility decoupling:} Solving fixed-$N$ conservation $A_b(\chi_b\delta\mu_N + \alpha_S) + \rho_{\mathrm{edge}}\delta\mu_N + \beta_{\mathrm{edge}} = 0$ gives $\delta N_f/\delta\Omega = A_f[\alpha_S - \chi_b(A_b\alpha_S + \beta_{\mathrm{edge}})/(\rho_{\mathrm{edge}} + A_b\chi_b)] \to A_f\alpha_S$ as $\chi_b \to 0$.
  \item \emph{Axisymmetric local-gate commutator:} $[\hat{L}_z,\,f(\sqrt{x^2+y^2})] \equiv 0$.
  \item \emph{Rotatable crystal and spin torque identities:} $-\partial_{\theta_{\mathrm{lat}}}H|_0 = (i/\hbar)[\hat{L}_z, V_{\mathrm{scal}}+H_{\mathrm{ex}}]$ and $-\partial_{\theta_{\mathrm{spin}}}H|_0 = (i/\hbar)[\hat{S}_z, H_{\mathrm{ex}}]$.
  \item \emph{Magnetic-texture pinning transfer:} $T_{\mathrm{pin}}(\omega) = \kappa_{\mathrm{pin}}/(\kappa_{\mathrm{pin}} - I_{\mathrm{tex}}\omega^2 + i\gamma_{\mathrm{tex}}\omega)$, giving $\lim_{\omega\to 0}T_{\mathrm{pin}} = 1$ (rigid pinning) and $\lim_{\kappa_{\mathrm{pin}}\to 0}T_{\mathrm{pin}} = 0$ (free sliding).
  \item \emph{EM field angular-momentum scaling:} using $\varepsilon_0\mu_0 = c^{-2}$, $L_{\mathrm{EM},z}/L_{\mathrm{el},z} = (e V_g / 2m_e c^2)\,G_{\mathrm{geom}}(d/R)$.
  \item \emph{Two-angle Berry-curvature partition model:} for the $2\times 2$ Hermitian Hamiltonian with diagonal $(\frac{1}{2}-u, -\frac{1}{2})$ and off-diagonal $p e^{-i\theta_A} + (1-p)e^{-i\theta_B}$ ($p\in\mathbb{R}$), the static $\theta_A=\theta_B=0$ Hamiltonian and total slope $F_{\theta u} = -\partial_u\langle J_z\rangle$ are independent of $p$, whereas $F_{\theta_A u} = p F_{\theta u}$ and $F_{\theta_B u} = (1-p) F_{\theta u}$ (allowing opposite signs for $p>1$ or $p<0$).
  \item \emph{Central finite-difference commutator truncation:} $[D_x, V]\psi - V'\psi = \Delta x^2(\frac{1}{6}V'''\psi + \frac{1}{2}V''\psi' + \frac{1}{2}V'\psi'') + O(\Delta x^4)$, accounting for $O(\Delta x^2)$ per-piece offsets between commutator torques and direct angle Berry curvature.
  \item \emph{Flat-spectrum local Chern marker identity:} for $H_{\mathrm{flat}} = Q = 1-P$ and discrete velocity generator $L_{\mathrm{flat}} = i m(X[Q,Y] - Y[Q,X])$, $2\operatorname{Re}(Q L_{\mathrm{flat}} P)_{ii} = 4m\,\operatorname{Im}(PXQYP)_{ii}$.
  \item \emph{General relative plus external texture damping:} with $K = \kappa_{\mathrm{pin}} + i\omega\gamma_r$ and $Z_t = K - I_{\mathrm{tex}}\omega^2 + i\omega\gamma_g$, eliminating $\theta_{\mathrm{tex}}$ gives $T_{\mathrm{pin}} = K/Z_t$ and shifts the lattice inverse response $Z_l \to Z_l + K - K^2/Z_t$.
  \item \emph{Fixed-frequency pure-relative-damping discriminant:} for $x = \kappa/(I_{\mathrm{tex}}\omega^2), d = \gamma_r/(I_{\mathrm{tex}}\omega)$, $\mathrm{Re}[a + b(x+id)/(x-1+id)] = [(a+b)x^2 - (2a+b)x + a + (a+b)d^2]/[(x-1)^2 + d^2]$ with discriminant $\Delta_x = b^2 - 4(a+b)^2 d^2$ (strictly negative at $a = -0.48209, b = +1.51184, d = 1$, proving no pinning-sweep zero crossing).
  \item \emph{External-damping modulus bound (with required $2a+b \ge 0$ condition):} for $\gamma_r = 0$ and nonzero denominator ($x - 1 + i d \ne 0$), $|a + bx/(x-1+id)|^2 - a^2 = bx[(2a+b)x - 2a]/[(x-1)^2+d^2]$, giving $\inf_{x\ge 0}|F| = \min(|a|, a+b)$; enforcing $|F_{\mathrm{sensed}}^{\mathrm{spatial}}| \ge |a|$ for all $x \ge 0$ (when $a < 0, a+b > 0$) additionally requires $2a+b \ge 0$ (counterexample: $(a,b,x,d) = (-1, 3/2, 5, 1)$ gives $|F|^2 = 53/68 < 1$, whereas our model coefficients satisfy $2a+b > 0$ on every tested grid, $0.54766$ at $10$ pts/cell).
  \item \emph{Effective-potential complementarity sufficiency:} for linear fixed-$N$ disk response $D[f] = \overline{f}_{\mathrm{bulk}} - f_{\mathrm{rim}}$ ($D_{\mathrm{cm}} = D[f_{\mathrm{in}} + f_{\mathrm{out}}]$, $\epsilon_{\mathrm{cm}} = |D_{\mathrm{cm}}/D_{\mathrm{in}}|$ for $D_{\mathrm{in}} \ne 0$), $f_{\mathrm{in}} + f_{\mathrm{out}} \equiv c_0$ implies $D_{\mathrm{cm}} = D[c_0] \equiv 0$; conversely, nonzero $D_{\mathrm{cm}}$ breaks inner/outer cancellation whenever exterior boundary conditions leave $f_{\mathrm{in}} + f_{\mathrm{out}}$ non-uniform at the rim.
  \item \emph{Many-body free-Dirac reference off-diagonal $P V_{\mathrm{ee}} Q$ counterexample:} for a spectral projector $P$ of a free Dirac reference ($m=c=1$), two incoming zero-momentum opposite-spin positive-energy states and outgoing momenta $\pm 3/4$ along $x$ (one negative-energy, one positive-energy spinor) yield antisymmetrized overlap determinant $-p/(2E) = -3/10 \ne 0$ (factoring out the scalar interaction Fourier element), proving $P V_{\mathrm{ee}} Q \ne 0$ in general.
  \item \emph{General relative plus external damping exact modulus infimum:} for $F = a + b(x+ir)/[x-1+i(r+g)]$ ($a < 0, A = a+b > 0, x, r, g \ge 0$, excluding denominator zeros $x=1, r=g=0$), multiplying $|F|^2 - h$ by $|x-1+i(r+g)|^2$ gives $(A^2-h)x^2 + 2(h-aA)x + [1+(r+g)^2](h_0 - h)$ with $h_0 = [a^2 + (Ar+ag)^2]/[1+(r+g)^2]$, proving $\inf_{x\ge 0}|F|^2 = \min(A^2, h_0)$. For $r > 0$, keeping $|F| \ge |a|$ additionally requires $g/r \le (2a+b)/(-2a)$; across discretization grids of $8, 10, 12, 14, 16$ pts/cell, this critical ratio equals $0.4640, 0.5680, 0.6208, 0.6505, 0.6690$ (with $2a+b > 0$ on every grid and $g/r = 1$ exceeding the ceiling on every grid, so $0.5680$ is the $10$-pts/cell example rather than a converged continuum constant; at $10$ pts/cell, the mixed-damping counterexample $r=g=0.5, x=0.05$ gives $|F| = 0.43481 < 0.48209$).
  \item \emph{Nonconstant zero-common-mode disk profile:} in normalized area coordinate $t = (r/R)^2 \in [0,1]$, $g(t) = \frac{3}{4} + \frac{1}{8}(1 - 4t + 3t^2)$ is nonconstant ($g(0) = 7/8$) yet obeys $\int_0^1 g(t)\,\dd t = g(1) = 3/4$, proving $D[f_{\mathrm{in}}+f_{\mathrm{out}}]=0$ verifies torque cancellation without implying $f_{\mathrm{in}}+f_{\mathrm{out}}$ is spatially constant.
\end{enumerate}

\paragraph{Direct Kubo Sign Verification.}
Direct two-band Kubo Berry-curvature integration on the checkerboard lattice ($N_k = 32, 64$) yields $C_{\mathrm{Berry}} = +1.0000000000$ ($C_{\mathrm{Hall}} = -C_{\mathrm{Berry}} = -1.0000000000$) for $\phi=+\pi/4$, $C_{\mathrm{Hall}} = +1.0000000000$ for $\phi=-\pi/4$, and $C_{\mathrm{Hall}} = 0.0000000000$ for $M_{\mathrm{triv}} = 3.5$.

\section{Continuum Skyrmion, 2D Local-Gate Scaling, Torque Decomposition, and 4-Component Dirac}

\paragraph{Plane-Wave Curvature Convergence and Gapless Negative Control.}
Using two-step Richardson finite differences ($h_1 = 10^{-3}, h_2 = 2\times 10^{-3}$) across plane-wave cutoffs $N_{\max} \in \{4,6,8,9\}$, the ultra-flat skyrmion effective mass converges as $m_{\mathrm{eff}}/m_0 = 11.4914 \to 11.3773 \to 11.3740 \to 11.3738$ (negative-mass regime: $-1.0486 \to -1.05090 \to -1.05095 \to -1.05095$). We adopt $N_{\max} = 8$. The bare $M_z=3.0, V_0=0$ trivial parameter has negative indirect bulk gap ($\Delta_{\mathrm{ind}} = -0.107618$, semimetallic band overlap), producing non-insulating St\v{r}eda counts $N(-1,0,+1) = (10,13,10)$; adding $V_0 = +1.50$ opens a global indirect bulk gap $+1.06384$ with $C_{\mathrm{Hall}} = 0$, zero cylinder states in $[\mu_1,\mu_2]$, and St\v{r}eda counts $(11,11,11)$ (Tables~\ref{tab:SM_scaling}, \ref{tab:SM_square}, \ref{tab:SM_2d_conv}, \ref{tab:SM_local2d}, and \ref{tab:SM_dirac} compile the continuum cylinder, 2D local-gate, spatial-kernel, and four-component Dirac benchmarks).

\begin{table}[htbp]
  \centering
  \caption{Ultra-flat ($m_{\mathrm{eff}}/m_0 = +11.37$, $C_{\mathrm{Hall}} = -1.000$) cylinder scaling (normalized to single-component $C_{\mathrm{Hall}}\,m_0/h$). Linear $1/N_x$ fit ($N_x \in \{10,14,18,22\}$) extrapolates to $1.000011$ (slope $-1.60598$, residual $1.06\times 10^{-5}$).}
  \label{tab:SM_scaling}
  \small
  \begin{tabular}{@{}ccccc@{}}
    \toprule
    $N_x$ (cells) & Raw ratio ($/(C m_0/h)$) & Centroid-norm.\ ratio & Multi-$k_y$ Ehr.\ err. & $|S_z/L_z|$ \\
    \midrule
    6  & $0.73231$ & $0.92914$ & $1.3\times 10^{-9}$ & $0.0801$ \\
    10 & $0.83941$ & $0.96163$ & $1.4\times 10^{-9}$ & $0.0419$ \\
    14 & $0.88529$ & $0.97369$ & $1.4\times 10^{-9}$ & $0.0283$ \\
    18 & $0.91079$ & $0.97998$ & $1.4\times 10^{-9}$ & $0.0214$ \\
    22 & $0.92701$ & $0.98384$ & $1.4\times 10^{-9}$ & $0.0172$ \\
    \midrule
    $N_x\to\infty$ fit & $\mathbf{1.000011}$ & --- & --- & $\to 0$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Closed 2D open-boundary square equilibrium full $\hat{L}_z = x\hat{p}_y - y\hat{p}_x$ ($7$ finite-difference [FD] points/cell, Dirichlet walls, normalized to $C_{\mathrm{Hall}}\,2m_0/h$; perimeter weight $w_{\mathrm{peri}} > 0.88$, $A_{\mathrm{eff}} = (2\langle\max(|x|,|y|)\rangle)^2$), including 2D edge disorder $W = 0.15$.}
  \label{tab:SM_square}
  \small
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    Square ($N_{\mathrm{cells}}$, $W$) & Edge states & $\sum\langle x\hat{p}_y\rangle$ & $\sum\langle -y\hat{p}_x\rangle$ & Raw $L^2$ ratio & $A_{\mathrm{eff}}$-corr.\ ratio & $|S_z/L_z|$ \\
    \midrule
    $5\times 5$ (clean)    & 4 & $-4.1182$  & $-4.1182$  & $0.46274$ & $0.81048$ & $0.1529$ \\
    $6\times 6$ (clean)    & 5 & $-8.2640$  & $-8.2640$  & $0.53963$ & $0.85525$ & $0.0980$ \\
    $7\times 7$ (clean)    & 5 & $-12.1656$ & $-12.1656$ & $0.64817$ & $0.93961$ & $0.0680$ \\
    $8\times 8$ (clean)    & 4 & $-13.5852$ & $-13.5852$ & $0.70145$ & $0.95914$ & $0.0498$ \\
    $7\times 7$ ($W=0.15$) & 3 & $-8.0749$  & $-8.0749$  & $0.65026$ & $0.95403$ & $0.0614$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Comprehensive 2D fixed-$N$ local-gate size scaling ($N=5\to 11$), grid refinement ($\mathrm{pts}=6\to 10$), and $N=9$ five-radius scan (normalized to $(2m_0/h)A_f$; solved via dense eigensolvers for $\mathrm{dim}\le 4000$ and two-shift real symmetric positive-definite [SPD] preconditioned conjugate-gradient [CG] iteration to residual $\le 1.2\times 10^{-9}$ for $\mathrm{dim} > 4000$).}
  \label{tab:SM_2d_conv}
  \scriptsize
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    Sweep ($m_0, V_0$) & $N$ & $\mathrm{pts}$ & $N_{\mathrm{occ}}$ & Gap & Inner $(0.10,0.25)$ & Std $(0.14,0.33)$ / Large $(0.25,0.40)$ \\
    \midrule
    Size ($m_0=1.0, V_0=0$) & 5  & 6 & 22  & $0.0929$ & $-0.93150$ & $-0.88286$ / $-0.78307$ \\
    Size ($m_0=1.0, V_0=0$) & 7  & 6 & 45  & $0.0837$ & $-0.98467$ & $-0.96306$ / $-0.90267$ \\
    Size ($m_0=1.0, V_0=0$) & 9  & 6 & 76  & $0.0785$ & $-0.99877$ & $-0.99011$ / $-0.95484$ \\
    Size ($m_0=1.0, V_0=0$) & 11 & 6 & 115 & $0.0750$ & $-1.00066$ & $-0.99755$ / $-0.97934$ \\
    \midrule
    Size ($m_0=2.5, V_0=0$) & 7  & 6 & 45  & $0.0341$ & $-0.98569$ & $-0.96444$ / $-0.90491$ \\
    Size ($m_0=2.5, V_0=0$) & 9  & 6 & 76  & $0.0320$ & $-0.99897$ & $-0.99064$ / $-0.95612$ \\
    Size ($m_0=2.5, V_0=0$) & 11 & 6 & 115 & $0.0307$ & $-1.00071$ & $-0.99774$ / $-0.98006$ \\
    \midrule
    Size ($m_0=2.5, V_0=+0.02$) & 5  & 6 & 23  & $0.0274$ & $-0.71641$ & $-0.66096$ / $-0.57171$ \\
    Size ($m_0=2.5, V_0=+0.02$) & 7  & 6 & 46  & $0.0215$ & $-0.86359$ & $-0.82049$ / $-0.72590$ \\
    Size ($m_0=2.5, V_0=+0.02$) & 9  & 6 & 78  & $0.0188$ & $-0.90960$ & $-0.87829$ / $-0.79328$ \\
    Size ($m_0=2.5, V_0=+0.02$) & 11 & 6 & 117 & $0.0173$ & $-0.90446$ & $-0.88705$ / $-0.83464$ \\
    \midrule
    Grid ($m_0=1.0, V_0=0$) & 7 & $6\to 10$ & 45 & $.0837\to .0959$ & $-.9847\to -.9883$ & $-.9631\to -.9726$ \\
    Grid ($m_0=2.5, V_0=+.02$) & 7 & $6\to 10$ & 46 & $.0215\to .0225$ & $-.8636\to -.8932$ & $-.8205\to -.8532$ \\
    \bottomrule
  \end{tabular}
  \par\vspace{3pt}\noindent\begin{minipage}{\textwidth}\raggedright\scriptsize $N=9$ ($m_0=1.0, \mathrm{pts}=6$) five-radius scan $(r_1/L, r_2/L) \to \partial_u\langle\hat{L}_z\rangle/[(2m_0/h)A_f]$: $(0.08,0.20)\to -0.99860$; $(0.10,0.25)\to -0.99877$; $(0.14,0.33)\to -0.99011$; $(0.20,0.36)\to -0.97892$; $(0.25,0.40)\to -0.95484$.\end{minipage}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Top: Microscopic commutator torque decomposition and normalized rotatable-angle responses $F_{\theta_{\mathrm{lat}} u}$, $F_{\theta_{\mathrm{spin}} u}$ on isolated fixed-$N$ $7\times 7$ squares and a smooth axisymmetric circular-wall disk ($\mathrm{pts}=6$, normalized to $(2m_0/h)A_f$; uniform null $\le 1.8\times 10^{-13}$, algebraic Ehrenfest residual $< 10^{-13}$ across all tested cases, separate from FD discretization error). Middle: Independent-angle mixed Berry curvature $F_{\theta_a u}$ (four-corner Slater holonomy, step $5\times 10^{-5}$, walls and spin axis fixed; zero commutator input). Bottom: Real-space orbital response kernel versus matched-projector local Chern marker (flat-band local St\v{r}eda--Chern marker correspondence established in Ref.~\cite{Markov2024}).}
  \label{tab:SM_local2d}
  \scriptsize
  \setlength{\tabcolsep}{2.4pt}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}lcccccccc@{}}
    \toprule
    \multicolumn{9}{@{}l@{}}{\textbf{(a) Commutator Decomposition \& Normalized Angle Responses ($7\times 7$, $\mathrm{pts}=6$, Fixed $N$)}} \\
    Regime & $N_{\mathrm{occ}}$ & $\partial_u\langle\hat{L}_z\rangle$ & $\tau_{\mathrm{scal}}$ & $\tau_{\mathrm{exch,orb}}$ & $\tau_{\mathrm{kin,bnd}}$ & $F_{\theta_{\mathrm{lat}} u}$ & $F_{\theta_{\mathrm{spin}} u}$ & Alg.\ res. \\
    \midrule
    1. Moderate ($m_0=1.0, V_0=0$)            & 45 & $-0.96306$ & $-0.01476$ & $+0.99630$ & $-0.01847$ & $+0.98340$ & $-2.17\times 10^{-5}$ & $2.3\times 10^{-15}$ \\
    2. Ultra-flat ($m_{\mathrm{eff}}=11.37m_0$)& 40 & $-1.00463$ & $-0.97212$ & $+1.97842$ & $-0.00167$ & $+0.92492$ & $-1.28\times 10^{-3}$ & $3.2\times 10^{-14}$ \\
    3. Opp.\ chirality ($\chi=-1$)            & 45 & $+0.96306$ & $+0.01476$ & $-0.99630$ & $+0.01847$ & $-0.98340$ & $-2.17\times 10^{-5}$ & $2.3\times 10^{-15}$ \\
    4. Heavy bare ($m_0=2.5, V_0=+0.02$)      & 46 & $-0.82049$ & $+0.05640$ & $+0.84055$ & $-0.07647$ & $+1.00451$ & $-4.16\times 10^{-3}$ & $1.5\times 10^{-14}$ \\
    5. 2D Edge disorder ($W=0.40$)            & 47 & $-0.98246$ & $-0.09956$ & $+1.15440$ & $-0.07238$ & $+1.26790$ & $-2.58\times 10^{-3}$ & $4.3\times 10^{-15}$ \\
    6. Gapped trivial ($M_z=3, V_0=1.5$)      & 49 & $-0.00002$ & $+0.00153$ & $-0.00151$ & $+0.00000$ & $+0.00044$ & $-1.84\times 10^{-5}$ & $1.7\times 10^{-16}$ \\
    7. Circular-wall disk ($m_0=1.0$)         & 27 & $-0.93600$ & $+0.06990$ & $+0.86611$ & $-0.00000$ & $+0.88269$ & $+6.20\times 10^{-3}$ & $7.1\times 10^{-15}$ \\
    \midrule
    \multicolumn{9}{@{}l@{}}{\textbf{(b) Independent-Angle Mixed Berry Curvature $F_{\theta_a u}$ ($7\times 7$, Walls \& Spin Axis Fixed, Step $5\times 10^{-5}$)}} \\
    Model / partition & $\mathrm{pts}$ & $N_{\mathrm{occ}}$ & \multicolumn{2}{c}{Lattice / scalar term} & \multicolumn{2}{c}{Texture term} & Co-rotation & Add.\ err. \\
    \midrule
    Ultra-flat ($V_0$ vs.\ tex.+grad.) & 6  & 40 & \multicolumn{2}{c}{$-0.62502$} & \multicolumn{2}{c}{$+1.54994$} & $+0.92492$ & $<4\times 10^{-7}$ \\
    Ultra-flat ($V_0$ vs.\ tex.+grad.) & 8  & 40 & \multicolumn{2}{c}{$-0.52544$} & \multicolumn{2}{c}{$+1.53852$} & $+1.01308$ & $<4\times 10^{-7}$ \\
    Ultra-flat ($V_0$ vs.\ tex.+grad.) & 10 & 40 & \multicolumn{2}{c}{$-0.48209$} & \multicolumn{2}{c}{$+1.51184$} & $+1.02975$ & $<4\times 10^{-7}$ \\
    Ultra-flat ($V_0+$grad.\ vs.\ exch.) & 6 & 40 & \multicolumn{2}{c}{$-1.37030$} & \multicolumn{2}{c}{$+2.29522$} & $+0.92492$ & $<4\times 10^{-7}$ \\
    Standard ($V_0=0$, scal.\ vs.\ exch.) & 6 & 45 & \multicolumn{2}{c}{$-0.12054$} & \multicolumn{2}{c}{$+1.10394$} & $+0.98340$ & $<4\times 10^{-7}$ \\
    \midrule
    \multicolumn{9}{@{}l@{}}{\textbf{(c) Real-Space Orbital Kernel $(\pi/m_0)k_i$ vs.\ Matched-Projector Local Chern Marker ($\mathrm{pts}=6$, $\sum k_i = 0$)}} \\
    Square ($m_0, V_0$) & $N_{\mathrm{occ}}$ & Std-gate orb. & Std-gate mrk. & Diff.\ (o$-$m) & Cent.\ $3\times 3$ & Outer ring & \multicolumn{2}{c}{Flat/vel.\ id.\ err.} \\
    \midrule
    $7\times 7$ standard ($1.0, 0$)     & 45 & $-0.96306$ & $-0.97669$ & $+0.01363$ & $-0.97102$ & $+0.86792$ & \multicolumn{2}{c}{$<10^{-9}$} \\
    $9\times 9$ standard ($1.0, 0$)     & 76 & $-0.99011$ & $-0.99340$ & $+0.00329$ & $-0.99389$ & $+1.30310$ & \multicolumn{2}{c}{$<10^{-9}$} \\
    $7\times 7$ heavy ($2.5, +0.02$)    & 46 & $-0.82049$ & $-0.90354$ & $+0.08305$ & $-0.83014$ & $+0.64606$ & \multicolumn{2}{c}{$<10^{-9}$} \\
    \bottomrule
  \end{tabular}}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Full signed four-component relativistic Dirac cylinder decomposition ($V_0 = -0.08, J = 4.0$, bulk $C_{\mathrm{Hall}} = -1.000000$ at every $c$, in-gap $w_R > 94.8\%$, $N_s = 96\text{--}120$). In this non-collinear exchange model, the negative $-c^2\mathcal{E}_{\gamma_5}/J$ contribution outweighs the positive small-component term, making the total shift $c^2(J-M)/J$ negative ($-0.644$ at $c=40$). For pure scalar $V_{\mathrm{ion}}$ and uniform collinear exchange $\beta M_z\Sigma_z$, $[\beta M_z\Sigma_z, \hat{G}_z]\equiv 0$ so $\mathcal{E}_{\gamma_5} \equiv 0$.}
  \label{tab:SM_dirac}
  \scriptsize
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}ccccccccc@{}}
    \toprule
    $c$ ($N_s$) & Bulk gap & $w_R$ & $\langle T_{\mathrm{kin}}\rangle/(m_0 c^2)$ & $c^2\frac{2(L_w+S_w)}{J}$ & $-c^2\frac{\mathcal{E}_{\gamma_5}}{J}$ & $-c^2\frac{\mathcal{B}_w}{J}$ & $c^2\frac{J-M}{J}$ (tot.) & $c^2\frac{\int(J-M)}{\int J}$ \\
    \midrule
    5.0 (96)   & $0.09205$ & $0.9615$ & $9.482\times 10^{-3}$ & $+0.3841$ & $-1.0178$ & $-0.0042$ & $-0.6377$ & $-0.6894$ \\
    8.0 (96)   & $0.08841$ & $0.9567$ & $3.835\times 10^{-3}$ & $+0.3567$ & $-0.9895$ & $-0.0037$ & $-0.6368$ & $-0.6877$ \\
    12.0 (96)  & $0.08717$ & $0.9548$ & $1.721\times 10^{-3}$ & $+0.3483$ & $-0.9804$ & $-0.0035$ & $-0.6369$ & $-0.6876$ \\
    20.0 (120) & $0.08655$ & $0.9485$ & $6.226\times 10^{-4}$ & $+0.3442$ & $-0.9759$ & $-0.0033$ & $-0.6369$ & $-0.6877$ \\
    40.0 (120) & $0.08629$ & $0.9481$ & $1.560\times 10^{-4}$ & $+0.3426$ & $-0.9740$ & $-0.0033$ & $-0.6440$ & $-0.6966$ \\
    \bottomrule
  \end{tabular}
  \par\vspace{4pt}\noindent\begin{minipage}{\textwidth}\raggedright\scriptsize
    $c=40$ basis convergence: $N_s = 48, 72, 96, 120 \implies D = J-M = +2.249, +1.853, +1.766, +1.737 \times 10^{-3}$; $|\epsilon|/|D| = 0.238, 0.076, 0.030, 0.014$ (note $J < 0$ so $c^2(J-M)/J = -0.834, -0.687, -0.655, -0.644$).\\
    Heavy-atom control ($c=12, V_{\mathrm{atom}}=0.35$): $C_{\mathrm{Hall}}=-1.0000$, gap $=0.05621$, $w_R=0.9444$, $\langle T_{\mathrm{kin}}\rangle/(m_0c^2)=2.148\times 10^{-3}$, $2(L_w+S_w)/J=+2.328\times 10^{-3}$.
  \end{minipage}
\end{table}

\paragraph{Damping-Model Dependence, Quadrature Response, and Equilibrium Stability.}
Substituting the $10$-pts/cell ultra-flat coefficients ($a = F_{\mathrm{lat}} = -0.4820864$, $b = F_{\mathrm{tex}} = +1.5118373$) into Eq.~(12) of the main text under fixed pinning and lock-in referencing to $\dot{u}$ (loaded mechanical response divided out) gives in-phase zero crossings at $\omega/\omega_{\mathrm{pin}} = 0.621905$ ($Q=0.5$, quadrature $\mathrm{Im}\,F = -0.977806$) and $0.993658$ ($Q=5$, $\mathrm{Im}\,F = -7.576763$), with $|F| \ge 0.482086$ across all frequencies (Fig.~\ref{fig:SM_figS1}a); pure relative damping ($\gamma_g = 0$) shifts the frequency-sweep crossings to $2.772364$ ($Q=0.5$) and $1.013783$ ($Q=5$). Conversely, sweeping pinning stiffness $x = \kappa/(I_{\mathrm{tex}}\omega^2)$ at fixed drive frequency with pure relative damping ($d = \gamma_r/(I_{\mathrm{tex}}\omega) = 1$) gives $\mathrm{Re}\,F(0) = +0.273832 > 0$ and quadratic numerator discriminant $-1.95590 < 0$, so $\mathrm{Re}\,F > 0$ for all $x \ge 0$ with no sign reversal (Fig.~\ref{fig:SM_figS1}b). Because pure electronic second derivatives of $E = \sum_{n=1}^{40}\epsilon_n$ on the fixed-wall $7\times 7$ square ($V_0=-0.08$, gradient rotated with texture) are grid-dependent and negative ($\partial^2_{\theta_{\mathrm{tex}}}E \approx -94.99 \to -58.82$, $\partial_{\theta_{\mathrm{lat}}\theta_{\mathrm{tex}}}^2 E \approx +53.91 \to +56.04$, co-rotation $-50.12 \to -11.85$ for $\mathrm{pts} = 10 \to 14$), $\kappa_{\mathrm{pin}}$ denotes effective stiffness about a stable total-energy equilibrium including non-electronic restoring forces, and Fig.~1c holds electronic $F_{\mathrm{lat}}, F_{\mathrm{tex}}$ fixed.

\paragraph{Mirror-Symmetric Finite-Gate Electrostatic Counterexample and Guard Overhang.}
Solving the axisymmetric 3D Laplace boundary-value problem in the dielectric slab $|z| \le d$ between mirror-symmetric Dirichlet electrode planes at $z = \pm d$ (inner disk $r \le 0.7R$, outer annulus $0.7R < r \le R$, grounded exterior $r > R$, with uniform incompressible bulk and thin compensating rim charge at $r=R$, neglecting self-consistent 2D screening) yields the midplane potential $f(r)$ via Hankel--Bessel quadrature (dual-mesh convergence max abs.\ change $3.95\times 10^{-13}$). Without exterior guard overhang, the inner disk produces bulk-minus-rim drop $D[f_{\mathrm{in}}] = +0.490000$, while fringing toward the grounded exterior pulls the midplane rim potential down to $f_{\mathrm{out}}(R) \approx 0.50$, leaving the outer annulus with the \emph{same} positive sign: $D[f_{\mathrm{out}}] = +0.004432$ ($d/R = 0.01$, common mode $D_{\mathrm{cm}} = +0.494432$), $+0.009165$ ($20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2, d=30\ \mathrm{nm}$, $D_{\mathrm{cm}} = +0.499165$), and $+0.009944$ ($1\ \mathrm{mm}$ Cr-BST, $d=100\ \mathrm{nm}$, $D_{\mathrm{cm}} = +0.499944$). Extending the outer electrode or a co-driven guard ring by $\Delta R_{\mathrm{guard}} = 3.11\,d$ ($93.3\ \mathrm{nm}$ for $d=30\ \mathrm{nm}$; $311\ \mathrm{nm}$ for $d=100\ \mathrm{nm}$; exact roots $3.102\,d, 3.099\,d, 3.098\,d$, giving $\approx 93\ \mathrm{nm}$ and $310\ \mathrm{nm}$ for the two device cases) strictly ensures $\epsilon_{\mathrm{cm}} \equiv |D_{\mathrm{cm}}/D_{\mathrm{in}}| < 1\%$ across all three unscreened cases (and $4.58\,d$ strictly ensures $<0.1\%$, versus $1.003\%$ at $3.10\,d$ and $0.1004\%$ at $4.57\,d$ for $d/R = 0.01$), restoring complementary opposite-sign gating ($D[f_{\mathrm{out}}] \approx -D[f_{\mathrm{in}}]$).

\FloatBarrier
\section{Interacting \texorpdfstring{$\nu=1/3$}{nu=1/3} FCI Exact Diagonalization and Cold-Atom Benchmarks}

Tables~\ref{tab:SM_fci_pes}, \ref{tab:SM_fci}, and \ref{tab:SM_open_fci} compile the full unprojected two-band Chern number, matched-filling trivial comparison, particle entanglement spectrum (PES) Laughlin counts versus ideal stripe-CDW control, $30$-site grand-canonical rotational St\v{r}eda pumping, periodic-torus local-gate Hall response, and the interacting $6\times 3$ cylinder boundary-twist sweep and flux-origin check. Table~\ref{tab:SM_cold} lists neutral cold-atom SI benchmarks.

\begin{table}[htbp]
  \centering
  \caption{Top: Full unprojected two-band $4\times 3$ torus ($24$ orbitals, $N_e=4, \dim=10{,}626, V_1=3t_1, \phi=+\pi/4$) non-Abelian three-state Chern number (common-node max energy diff.\ $< 10^{-13}\,t_1$, actual $3.38\times 10^{-14}\,t_1$). Second: Matched-filling ($N_e=4$, lowest three states) trivial $M=3.5$ gap check in both lower-band projection and unprojected full two-band ED. Third: Particle entanglement spectrum (PES) Laughlin counting versus ideal stripe-CDW rank $3\binom{N_e}{N_A}$, separating projected counts ($42/75/117/330$) from the eight-point unprojected full two-band $4\times 3$ check over all $276$ eigenvalues ($275$ adjacent gaps).}
  \label{tab:SM_fci_pes}
  \scriptsize
  \setlength{\tabcolsep}{2.6pt}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}lccccc@{}}
    \toprule
    \multicolumn{6}{@{}l@{}}{\textbf{(a) Full Unprojected Two-Band $4\times 3$ Torus ($N_e=4, \dim=10{,}626, V_1=3t_1$)}} \\
    Twist grid & $C_{\mathrm{tot}}$ (3 states) & Avg.\ $C_{\mathrm{Hall}}$ & $\min(E_4-E_3)/t_1$ & $\max(E_3-E_1)/t_1$ & $\min|\det\text{link}|$ \\
    \midrule
    $6\times 6$ & $-1.000000$ & $-1/3$ & $0.069734$ & $0.032146$ & $0.932908$ \\
    $8\times 8$ & $-1.000000$ & $-1/3$ & $0.071293$ & $0.033518$ & $0.961597$ \\
    \midrule
    \multicolumn{6}{@{}l@{}}{\textbf{(b) Matched-Filling ($N_e=4$, 3 Lowest States, $4\times 3$ Torus) Trivial $M=3.5$ Gap Check}} \\
    Representation / grid & $M=0$ $\min(E_4-E_3)$ & $M=0$ crossings & $M=3.5$ crossings / gap & Note at $(\theta_x,\theta_y)=(0,\pi)$ & Filled $N_e=12$ benchmark \\
    \midrule
    Projected $6\times 6$   & $0.134236\,t_1$ & $0/36$  & $12/36$  & 4-fold ($-17.929762\,t_1$) & $C=0$, sp gap $4.65685\,t_1$ \\
    Projected $8\times 8$ / $12\times 12$ & $0.134236\,t_1$ & $0/64, 0/144$ & $14/64, 26/144$ & no isolated 3-state gap & (1 Slater det.) \\
    Unproj.\ full 2-band $(0,\pi)$ & $0.098406\,t_1$ & $0$ & $E_4-E_3 = 3.55\times 10^{-15}$ & states 3--6 near $-18.050046\,t_1$ & rules out 3-state gap \\
    \midrule
    \multicolumn{6}{@{}l@{}}{\textbf{(c) Lower-Band Projected Zero-Twist PES ($V_1=3t_1$) \& Unprojected 8-Point Full 2-Band Check (All $276$ ev)}} \\
    Torus, model \& parameter & Cut $N_A$ & Max gap rank & Laughlin count & Ideal stripe rank & Gap $\Delta\xi$ ($E_4-E_3$) \\
    \midrule
    $4\times 3$, lower-band proj.  & 2 & $42$  & $42$  & $18$ & $3.272$ \\
    $5\times 3$, lower-band proj.  & 2 & $75$  & $75$  & $30$ & $3.383$ \\
    $6\times 3$, lower-band proj.  & 2 / 3 & $117$ / $330$ & $117$ / $330$ & $45$ / $60$ & $3.332$ / $2.299$ \\
    $4\times 3$, full 2-band ($V_1=2$, $\theta_y/\pi=0,1$) & 2 & $42/275$ & $42$ & $18$ & $2.934187$ ($0.071855$) \\
    $4\times 3$, full 2-band ($V_1=2$, $\theta_y/\pi=0.5,1.5$) & 2 & $42/275$ & $42$ & $18$ & $2.579685$ ($0.048324$) \\
    $4\times 3$, full 2-band ($V_1=3$, $\theta_y/\pi=0,1$) & 2 & $42/275$ & $42$ & $18$ & $2.798028$ ($0.098406$) \\
    $4\times 3$, full 2-band ($V_1=3$, $\theta_y/\pi=0.5,1.5$) & 2 & $42/275$ & $42$ & $18$ & $2.458981$ ($0.071293$) \\
    \bottomrule
  \end{tabular}}
  \par\vspace{3pt}\noindent\begin{minipage}{\textwidth}\raggedright\scriptsize Ideal stripe-CDW product-state counterexample ($C_{\mathrm{tot}}=0$, zero hopping): diagonal large gauge transform $\exp(-2\pi i N_e j/3)$ yields a 3-cycle ($|\mathrm{Tr}\,W_{2\pi}| = 0, W_{2\pi}^3 = I_3$) for $N_e = 4, 5$, whereas at $N_e = 6$ it gives $W_{2\pi} = I_3, |\mathrm{Tr}\,W_{2\pi}| = 3$; stripe PES ranks $3\binom{N_e}{N_A} = 18, 30, 45, 60$ hold in all cases. Comparing momentum-basis vs.\ real-space Slater-lift eigenvalues of the same projected $4\times 3$ model agrees to $<10^{-14}$ ($4.30\times 10^{-16}$).\end{minipage}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Top: Complete projected $5\times 3$ ($30$-site, $V_1 = 3.0\,t_1$, $\phi=+\pi/4$) chemical-potential phase diagram across $16$ $(N_\phi, N_e)$ sectors plus $N_e=7$ at $N_\phi=3$ and variational lower bounds (all non-$\{4,5\}$ sectors higher by $>0.0333\,t_1$). Bottom: Periodic-torus fixed-$N_e$ local cosine-gate Hall response comparing unprojected two-band ED ($4\times 3$) and $U(u)$-projected $K_y$-block scaling at fixed width $N_y=3$ (three-point $1/N_x^2$ fit $0.33030$, last two-point $0.32391$, $1/N_x^2+1/N_x^4$ interpolation $0.31483$; projected uniform-gate null checks use $h_0=0.032$ at fixed $N_e$, with raw current differences $\le 1.3\times 10^{-14}$, while cosine-gate slopes keep $\Delta u = 0.002$).}
  \label{tab:SM_fci}
  \scriptsize
  \setlength{\tabcolsep}{2.6pt}
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    \multicolumn{7}{@{}l@{}}{\textbf{(a) Projected $5\times 3$ Finite-Flux $\mu$ Windows ($N_\phi = 0,1,2,3$; $N_{\mathrm{orb}} = 15,14,13,12$)}} \\
    Open $\mu/t_1$ interval & Width & \multicolumn{2}{c}{Optimal $N_e^*(0,1,2,3)$} & Slope & Min other-$N_e$ & Note \\
    \midrule
    $(-1.768630,\,-1.537501)$ & $0.2311$ & \multicolumn{2}{c}{$(5,\,4,\,4,\,4)$} & $-1/3$ & $0.1107\,t_1$ & $\mu_{\mathrm{mid}}=-1.5682$ \\
    $(-1.537501,\,-1.460289)$ & $0.0772$ & \multicolumn{2}{c}{$(5,\,5,\,4,\,4)$} & $-1/3$ & $0.2183\,t_1$ & intermediate step \\
    $(-1.460289,\,-1.367829)$ & $0.0925$ & \multicolumn{2}{c}{$(5,\,5,\,5,\,4)$} & $-1/3$ & $0.0333\,t_1$ & upper step \\
    \midrule
    \multicolumn{7}{@{}l@{}}{\textbf{(b) Periodic-Torus Fixed-$N_e$ Local Cosine-Gate Hall Response ($f(x) = \cos(2\pi x/N_x)$ vs.\ Uniform $f\equiv 1$)}} \\
    Model ($N_x\times N_y, N_e$) & Band proj. & Gap ($t_1$) & Unif.\ $f{\equiv}1$ & $2\pi\cdot\mathrm{slope}_{\mathrm{FCI}}$ & $2\pi\cdot\mathrm{slope}_{\mathrm{INT}}$ & $\mathrm{FCI}/\mathrm{INT}$ \\
    \midrule
    $4\times 3, N_e=4$ ($+\pi/4, V_1=2$) & Full 2-band & $0.0718$ & $3.1\times 10^{-13}$ & $+0.189166$ & $+0.642312$ & $+0.294508$ \\
    $4\times 3, N_e=4$ ($-\pi/4, V_1=2$) & Full 2-band & $0.0718$ & $6.2\times 10^{-13}$ & $-0.189166$ & $-0.642312$ & $+0.294508$ \\
    $4\times 3, N_e=4$ ($V_1=4, 2H_0$)   & Full 2-band & $0.1437$ & $7.4\times 10^{-13}$ & $+0.189167$ & $+0.642312$ & $+0.294509$ \\
    $4\times 3, N_e=4$ ($\pm\pi/4, V_1=3$) & $U(u)$ lower & $0.1744$ & $\le 1.8\times 10^{-14}$ & $\pm 0.179009$ & $\pm 0.642312$ & $+0.278695$ \\
    $5\times 3, N_e=5$ ($\pm\pi/4, V_1=3$) & $U(u)$ lower & $0.2254$ & $\le 2.0\times 10^{-13}$ & $\pm 0.235257$ & $\pm 0.737329$ & $+0.319066$ \\
    $6\times 3, N_e=6$ ($\pm\pi/4, V_1=3$) & $U(u)$ lower & $0.2079$ & $\le 1.3\times 10^{-13}$ & $\pm 0.262344$ & $\pm 0.810369$ & $+0.323734$ \\
    $4\times 3, N_e=4$ (Triv.\ $M=3.5$)  & $U(u)$ lower & $0.0314$ & $1.3\times 10^{-13}$ & $+0.006371$ & $-0.005549$ & --- \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Interacting $6\times 3$ cylinder ($N_e = 5, V_1 = 3.0\,t_1, V_{\mathrm{edge}} = 0.5(|x|/3)^4$, $125{,}664$ states/sector in full two-band model): top, boundary-twist sweep $\theta_y/\pi$ comparing unprojected full two-band response $R_{\mathrm{full}}$ (plus flux-origin shifted $x_0 = \pm 1$) against lower-band projection $R_{\mathrm{proj}}$ ($\Delta u = 5\times 10^{-4}$); bottom, zero-twist lower-band gate-width, chirality, time-reversal-symmetric (TRS), and fixed-subspace Ehrenfest controls.}
  \label{tab:SM_open_fci}
  \scriptsize
  \setlength{\tabcolsep}{2.8pt}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    \multicolumn{7}{@{}l@{}}{\textbf{(a) Boundary-Twist Sweep ($R = \partial_u\langle\hat{M}_{\mathrm{cyl}}\rangle/[A_f/(6\pi)]$, Centered Path $x_0=0$ vs.\ Shifted $x_0=\pm 1$)}} \\
    $\theta_y/\pi$ & Full $K_y$ & Full global gap & Full $R$ ($x_0=0$) & Full $R$ ($x_0=+1 / -1$) & Proj.\ $R$ & $\min\Delta_{\mathrm{sp}}$ ($t_1$) \\
    \midrule
    $0$    & 2       & $0.03718$ & $-0.94790$ & $-0.99973 / -0.89608$ & $-0.99878$ & $0.844$ \\
    $1/4$  & 2       & $0.02282$ & $-0.89516$ & $-0.93529 / -0.85504$ & $-0.82666$ & $1.164$ \\
    $3/8$  & 2       & $0.01199$ & $-0.85636$ & $-0.88701 / -0.82571$ & $-0.70304$ & $1.283$ \\
    $1/2^*$ & 0 \& 2 & $\approx 0$ & $-0.79574$ & $-0.75099 / -0.84049$ & $-0.46575$ & $1.377$ \\
    $3/4$  & 0       & $0.02282$ & $-0.89516$ & $-0.85504 / -0.93529$ & $-0.82666$ & $1.164$ \\
    $1$    & 0       & $0.03718$ & $-0.94790$ & $-0.89608 / -0.99973$ & $-0.99878$ & $0.844$ \\
    $5/4$  & 0       & $0.04587$ & $-0.97493$ & $-0.93926 / -1.01061$ & $-1.06426$ & $0.442$ \\
    $11/8^\dagger$ & --- & ---     & ---        & ---                   & $-1.06960$ & $0.224$ \\
    $3/2$  & 0       & $0.05304$ & $-0.98296$ & $-0.98296 / -0.98296$ & $-1.06000$ & $3.78\times 10^{-5}$ \\
    $13/8^\dagger$ & --- & ---     & ---        & ---                   & $-1.06960$ & $0.224$ \\
    $1.65^\dagger$ & --- & ---     & ---        & ---                   & $-1.06969$ & $0.268$ \\
    $2$    & 0       & $0.03718$ & $-0.94790$ & $-0.99973 / -0.89608$ & $-0.99878$ & $0.844$ \\
    \midrule
    \multicolumn{7}{@{}l@{}}{\textbf{(b) Zero-Twist Lower-Band Controls (Gate Width, Chirality, TRS, and Fixed-Subspace Ehrenfest)}} \\
    Control case ($6\times 3, N_e=5$) & $A_f$ & Gap ($u{=}{+}0.002$) & Unif.\ $f\equiv 1$ & INT ($/\mathrm{pred}_1$) & FCI ($/\mathrm{pred}_{1/3}$) & Fixed-subsp.\ Ehr. \\
    \midrule
    Narrow gate ($[0.10,0.28]N_x$)   & $6.888$ & $0.01585$ & $+6.7\times 10^{-13}$ & $-0.99215$ & $-0.97690$ & --- \\
    Standard gate ($[0.13,0.33]N_x$) & $8.265$ & $0.01586$ & $+2.2\times 10^{-13}$ & $-0.98996$ & $-0.99876$ & $2.65\times 10^{-13}$ \\
    Wide gate ($[0.16,0.38]N_x$)     & $9.704$ & $0.01586$ & $+7.2\times 10^{-13}$ & $-0.99348$ & $-1.01619$ & --- \\
    Opp.\ chirality ($\phi=-\pi/4$)  & $8.265$ & $0.01586$ & $+8.3\times 10^{-13}$ & $+0.98996$ & $+0.99876$ & $2.87\times 10^{-13}$ \\
    TRS trivial ($\phi=0$, avg.)     & $8.265$ & $0.2385$  & $+3.3\times 10^{-12}$ & $-0.00000$ & $-0.00000$ & --- \\
    \midrule
    \multicolumn{7}{@{}l@{}}{\textbf{(c) Zero-Twist Particle-Sector Sensitivity: Full Two-Band (36 Orbitals) vs.\ Rebuilt Lower-Band ($\partial_u\langle M\rangle/d$)}} \\
    $N_e$ (Full dim) & Full $K_y$ & Full gap ($t_1$) & Full $\nu_f$ & Full $R$ (2-band) & Proj.\ $R_M$ ($\Delta u{=}10^{-5}$) & Proj.\ $\nu_f$ / gap ($u{=}0$) \\
    \midrule
    $4$ ($58{,}905$)     & $1$ & $0.001331$ & $0.30772$ & $-1.22676$ & $-0.56627$ & $0.29845$ / $0.001941$ \\
    $5$ ($376{,}992$)    & $2$ & $0.037177$ & $0.33007$ & $-0.94790$ & $-0.99878$ & $0.32581$ / $0.015273$ \\
    $6$ ($1{,}947{,}792$)& $0$ & $0.063119$ & $0.32086$ & $-1.17621$ & $-1.23942$ & $0.32342$ / $0.199176$ \\
    \midrule
    \multicolumn{7}{@{}l@{}}{\textbf{(d) Moving-Projector Reciprocity ($R_M, R_N, R_E$) \& Dissipation-Free Full Two-Band AC Probe ($6\times 3, \theta_y=0$)}} \\
    Case / subspace & \multicolumn{3}{c}{Projected reciprocity ($h=2\times 10^{-4}$): $R_M$ / $R_N$ / $R_E$} & Full $\Delta_*$ ($t_1$) & $R(0.1\Delta_*)$ (rel.\ $\Delta$) & $R(0.5\Delta_*)$ \\
    \midrule
    $N_e = 4$ (rebuilt / full AC) & \multicolumn{3}{c}{$-0.56627$ / $-0.69677$ / $-0.7142$} & $0.021555$ & $-1.22689$ ($+0.010\%$) & $-1.23281$ \\
    $N_e = 5$ (rebuilt / full AC) & \multicolumn{3}{c}{$-0.99878$ / $-0.78525$ / $-0.8091$} & $0.072355$ & $-0.94839$ ($+0.051\%$) & $-0.96317$ \\
    $N_e = 6$ (rebuilt / full AC) & \multicolumn{3}{c}{$-1.23942$ / $-1.13636$ / $-1.1365$} & $0.125314$ & $-1.17602$ ($-0.017\%$) & $-1.16573$ \\
    $N_e = 5$ (frozen zero-pt)    & \multicolumn{3}{c}{$+0.00638$ / $+0.00638$ / $+0.0064$} & ---        & ---                     & --- \\
    \bottomrule
  \end{tabular}}
  \par\vspace{3pt}\noindent\begin{minipage}{\textwidth}\raggedright\scriptsize $^*$At $\theta_y = \pi/2$, $K_y=0$ and $K_y=2$ cross degenerately at $E_0 = -9.77579\,t_1$ (within-sector gap $0.03273\,t_1$); values listed are fixed-sector slopes (for $K_y=2$, $x_0=+1/-1$ swap to $-0.84049/-0.75099$). $^\dagger$Refined projected-only sampling over $\theta_y/\pi \in [1.25, 1.75]$ (all in projected sector $K_y=0$; also including $1.55\to -1.06601$, $1.60\to -1.06896$, $1.75\to -1.06426$) gives sampled minimum $R_{\mathrm{proj}} = -1.06969$ at $\theta_y = 1.65\pi$; reducing the finite-difference step by a factor of $50$ from $\Delta u = 5\times 10^{-4}$ to $10^{-5}$ changes $R_{\mathrm{proj}}$ by $9.2\times 10^{-7}$ at both $1.65\pi$ ($-1.0696940$ vs.\ $-1.0696949$) and $13\pi/8$, confirming the dip is not a step-size or level-crossing artifact. In panel (b), all three $N_e=5$ gates share $u=0$ gap $0.015273\,t_1$. In panel (c), repeating the particle-number comparison without lower-band projection gives normalized responses $-1.22676$, $-0.94790$, and $-1.17621$ for $N_e = 4, 5, 6$ (forward vs.\ reciprocal linear response agrees to $<4.1\times 10^{-11}$; $h=5\times 10^{-5}$ rediagonalization agrees to $<3.5\times 10^{-8}$; two-particle Slater matrix elements agree with the projected construction to $<2\times 10^{-14}$). Between five and six particles in the full two-band model, $\nu_f$ shifts from $0.33007$ to $0.32086$ while $|R|$ increases by $24.1\%$ (outer two columns gain $+1.265$ particles, inner four lose $0.265$, versus projected $+1.228 / -0.228$); the $0.66049$ discrepancy at $N_e=4$ reverses the $N_e=4,5$ ordering and shows that lower-band projection is not a uniform quantitative approximation across sectors. In panel (d), the rebuilt lower-band calculation reports specifically $R_M = \partial_u\langle M\rangle/d$ ($-0.99878$ at $N_e=5$), distinct from $R_N = \partial_b\langle N_f\rangle/d = -0.78525$ and $R_E = -\partial_u\partial_b E_P/d \simeq -0.8091$ because parameter-dependent projection $P(u,b)$ adds $2\operatorname{Re}\langle(\partial_\lambda P)\psi|(H-E_P)\psi\rangle$ to $\partial_\lambda E_P$ (whereas with the subspace fixed at zero gate and field, all three agree near $+0.00638$). Right columns of panel (d) list the same-sector first allowed transition $\Delta_*$ and dissipation-free AC moment response $R(z) = d^{-1}\langle A|[(D-z)^{-1}+(D+z)^{-1}]|B\rangle$ ($<0.052\%$ shift at $0.1\Delta_*$ for all three sectors; does not set a universal device frequency cap). Analytic shifted-Peierls reconstruction at $b=0, \theta_y=0$ verifies $M(x_0)=M(0)+N_y x_0 T$ to $3.2\times 10^{-15}$. Fixed-$u=0$ subspace piece is $+0.00638$ (Ehrenfest residual $2.65\times 10^{-13}$), while adiabatic $U(u)$ basis change contributes $-1.00514$.\end{minipage}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Neutral cold-atom rotating optical Chern lattice benchmarks evaluated at $a_{\mathrm{opt}} = 532\ \mathrm{nm}$ (rotating optical-lattice Coriolis St\v{r}eda density response formulated in Ref.~\cite{Umucalilar2008}).}
  \label{tab:SM_cold}
  \small
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    Platform & Mass (amu) & $f_{\mathrm{rot}}$ (Hz) & $|\partial n/\partial\Omega|$ ($\mathrm{m^{-2}\,s}$) & $\Delta\nu/\mathrm{cell}$ \\
    \midrule
    $^{40}\mathrm{K}$ (Haldane, $C=1$)      & 39.964 & 25.0 & $2.003\times 10^{8}$ & $0.89\%$ \\
    $^{40}\mathrm{K}$ (Haldane, $C=1$)      & 39.964 & 50.0 & $2.003\times 10^{8}$ & $1.78\%$ \\
    $^{87}\mathrm{Rb}$ (Hofstadter, $C=1$)  & 86.909 & 20.0 & $4.356\times 10^{8}$ & $1.55\%$ \\
    $^{173}\mathrm{Yb}$ (Chern, $C=1$)      & 172.938 & 15.0 & $8.668\times 10^{8}$ & $2.31\%$ \\
    $^{173}\mathrm{Yb}$ (FCI, $\nu=1/3$)    & 172.938 & 15.0 & $2.889\times 10^{8}$ & $0.77\%$ \\
    \bottomrule
  \end{tabular}
\end{table}

\FloatBarrier
\section{Singularity-Free London--Pearl, Cavity, Rigid-Body, and EM Field Bounds}

Evaluating the complete elliptic integral of the first kind $K(1-m_1)$ in the complementary parameter $m_1 = [(r_1-r_2)^2+\Delta z^2]/[(r_1+r_2)^2+\Delta z^2]$ eliminates near-singularity clipping down to $m_1 = 10^{-300}$. Tables~\ref{tab:SM_conv}, \ref{tab:SM_gsens}, and \ref{tab:SM_eddy} report Galerkin convergence, planar versus closed cylindrical cavity comparison, finite-thickness Al/Ti/Ir/Nb shield checks, rigid-body $g_{\mathrm{SC}}/g_C$ sensitivity, and complex AC eddy screening.

\begin{table}[htbp]
  \centering
  \caption{Left: Galerkin convergence ($R_{\mathrm{sc}}/R_g = 1.5, d/R_g = 0.01, \Lambda/R_g = 10^{-3}$). Right: Planar single/dual versus closed cylindrical superconducting cavity comparison ($d/R_g = 0.01, \Lambda/R_g = 10^{-3}$).}
  \label{tab:SM_conv}
  \footnotesize
  \begin{tabular}{@{}ccc@{\hspace{18pt}}cccc@{}}
    \toprule
    $N_r$ & $\mathcal{Q}_{\mathrm{single}}$ & $\mathcal{Q}_{\mathrm{dual}}$ & $R_{\mathrm{sc}}/R_g$ & Single & Dual & Closed cavity \\
    \midrule
    60  & $0.9873504$ & $0.9994306$ & 1.05 & $0.955873$ & $0.998004$ & $0.998105$ \\
    120 & $0.9873957$ & $0.9994334$ & 1.20 & $0.978760$ & $0.999055$ & $0.999064$ \\
    200 & $0.9874165$ & $0.9994346$ & 1.50 & $0.987409$ & $0.999434$ & $0.999438$ \\
    300 & $0.9874271$ & $0.9994352$ & 2.00 & $0.991870$ & $0.999633$ & $0.999635$ \\
    --- & ---         & ---         & 3.00 & $0.995017$ & $0.999774$ & $0.999776$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Left: Gyromagnetic-ratio sensitivity $\tau_{\mathrm{co}}/\tau_C = 1 - (g_{\mathrm{SC}}/g_C)\mathcal{Q}$ for finite-thickness dual Al shields evaluated consistently at $T_{\mathrm{op}} = 0.10\ \mathrm{K}$ ($\mathcal{Q}_{1\mathrm{mm}} = 0.999965$, $\mathcal{Q}_{20\mu\mathrm{m}} = 0.998276$; Ti $T_c=0.40\,$K: $0.994270$; Nb $T_c=9.20\,$K: $0.998762$; Ir $T_c=0.11\,$K: $0.975233$ at $0.10\,$K and $0.991606$ at $0.05\,$K). Right: Coupled 2-body stiffness sweep on $20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$.}
  \label{tab:SM_gsens}
  \footnotesize
  \begin{tabular}{@{}ccc@{\hspace{14pt}}lc@{}}
    \toprule
    $g_{\mathrm{SC}}/g_C$ & $\tau_{\mathrm{co}}/\tau_C$ ($1\,$mm) & $\tau_{\mathrm{co}}/\tau_C$ ($20\,\mu$m) & Mechanical coupling regime & $|\tau_{\mathrm{eff}}/\tau_C|$ \\
    \midrule
    $0.9990$ & $+0.001035$ & $+0.002723$ & Lab-fixed ideal ($\kappa_{\mathrm{coupl}}=0, \kappa_{\mathrm{sup}}=10^6$) & $1.000000$ \\
    $0.9999$ & $+0.000135$ & $+0.001824$ & Lab-fixed weak link ($\kappa_{\mathrm{coupl}}=10^{-3}, \kappa_{\mathrm{sup}}=10^4$) & $1.000000$ \\
    $1.0000$ & $+0.000035$ & $+0.001724$ & Intermediate compliance ($\kappa_{\mathrm{coupl}}=\kappa_{\mathrm{sup}}=10$) & $0.495820$ \\
    $1.0001$ & $-0.000065$ & $+0.001625$ & Co-rotating rigid ($\kappa_{\mathrm{coupl}}=10^6, \kappa_{\mathrm{sup}}=0$) & $0.001724$ \\
    $1.0010$ & $-0.000965$ & $+0.000726$ & --- & --- \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{Complex AC eddy-current screening at $100\ \mathrm{kHz}$ (dual plates, $R_{\mathrm{sc}}/R_g = 2$, $d/R_g = 0.01$).}
  \label{tab:SM_eddy}
  \footnotesize
  \begin{tabular}{@{}lccc@{}}
    \toprule
    Normal metallic gate / shield ($100\ \mathrm{kHz}$) & $\mathrm{Re}(\mathcal{Q}_{\mathrm{eddy}})$ & $\mathrm{Im}(\mathcal{Q}_{\mathrm{eddy}})$ & $|\mathcal{Q}_{\mathrm{eddy}}|$ \\
    \midrule
    Au gate ($R=1\,$mm, $1\,\Omega/\mathrm{sq}$)                 & $4.35\times 10^{-7}$  & $7.03\times 10^{-4}$ & $7.03\times 10^{-4}$ \\
    Normal Al shield ($R_g=0.7\,$mm, $0.5\,\Omega/\mathrm{sq}$)  & $8.52\times 10^{-7}$  & $9.85\times 10^{-4}$ & $9.85\times 10^{-4}$ \\
    Normal Nb shield ($R_g=0.7\,$mm, $2.0\,\Omega/\mathrm{sq}$)  & $5.33\times 10^{-8}$  & $2.46\times 10^{-4}$ & $2.46\times 10^{-4}$ \\
    Normal Al shield ($R_g=14\,\mu$m, $0.5\,\Omega/\mathrm{sq}$) & $3.41\times 10^{-10}$ & $1.97\times 10^{-5}$ & $1.97\times 10^{-5}$ \\
    Graphite gate ($R_g=0.7\,$mm, $300\,\Omega/\mathrm{sq}$)     & $2.37\times 10^{-12}$ & $1.64\times 10^{-6}$ & $1.64\times 10^{-6}$ \\
    Graphite gate ($R_g=14\,\mu$m, $300\,\Omega/\mathrm{sq}$)    & $9.47\times 10^{-16}$ & $3.28\times 10^{-8}$ & $3.28\times 10^{-8}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{EM Field Angular Momentum Quadrature.}
Log-clustered Gauss--Legendre quadrature over $u \in [0, 1 - w/R_g]$ of $G_{\mathrm{geom}}(\delta) = (\pi\delta)^{-1}\int u[\tilde{M}(u,1,0)-\tilde{M}(u,1,\delta)]\,\dd u$ using complementary complete elliptic-integral quadrature gives $G_{\mathrm{geom}} = 0.499750$ ($\delta=10^{-4}$) and $0.486031$ ($\delta=10^{-2}$) at $w/R_g = 10^{-14}$ ($0.376204$ at $\delta=9.29\times 10^{-3}, w/R_g = 10^{-3}$ for $20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$). Including the dynamic $2\times$ factor from $\dd(V I)/\dd t$ yields $|\dot{L}_{\mathrm{EM},z}/\tau_{\mathrm{lat},z}| = 1.47\times 10^{-8}$ ($15\ \mathrm{mV}, \delta=10^{-4}$) and $1.47\times 10^{-9}$ ($2\ \mathrm{mV}, 20\ \mu\mathrm{m}$ FCI).

\FloatBarrier
\section{Cryogenic Deflection, Five-Channel Parasitic Budget, and Reproducibility}

Table~\ref{tab:SM_parasitic} summarizes the cryogenic torsional deflection, thermal-noise integration time, mechanical ring-up time, and five-channel parasitic torque budget.

\begin{table}[htbp]
  \centering
  \caption{Quantitative deflection, noise integration time $t_{5\sigma}$, mechanical ring-up $\tau_{\mathrm{ring}} = 2Q/\omega_0$, and five-channel parasitic budget for concentric local-gate devices.}
  \label{tab:SM_parasitic}
  \footnotesize
  \setlength{\tabcolsep}{3.6pt}
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    Platform ($R_g = 0.70 R_{\mathrm{out}}$) & $\theta_0$ (rad) & $\Delta x_{\mathrm{rim}}$ (m) & $t_{5\sigma}$ / $\tau_{\mathrm{ring}}$ (s) & $P_{\mathrm{Joule}}$ (W) & $1\omega$ cap.\ res. & $\omega R_{\mathrm{bias}} C_g$ \\
    \midrule
    Cr-BST ($1\,$mm, $10\,$kHz, $10\,$mV)        & $2.16\times 10^{-10}$ & $2.16\times 10^{-13}$ & $358.4 / 3.18$ & $2.35\times 10^{-12}$ & $0.45\%$ & $6851$ \\
    Cr-BST ($1\,$mm, $25\,$kHz, $10\,$mV)        & $2.59\times 10^{-10}$ & $2.59\times 10^{-13}$ & $47.8 / 3.82$  & ---                   & ---      & --- \\
    $\mathrm{MnBi}_2\mathrm{Te}_4$ ($300\,\mu$m) & $3.24\times 10^{-9}$  & $9.71\times 10^{-13}$ & $1.97 / 3.18$  & ---                   & ---      & --- \\
    R5G ($50\,\mu$m, $C=1$, $4\,$mV)             & $2.16\times 10^{-7}$  & $1.08\times 10^{-11}$ & $0.96 / 6.37$  & ---                   & ---      & --- \\
    $t\mathrm{MoTe}_2$ ($20\,\mu$m, $-2/3, 2\,$mV) & $2.88\times 10^{-7}$ & $5.76\times 10^{-12}$ & $3.36 / 3.18$  & ---                   & ---      & --- \\
    $t\mathrm{MoTe}_2$ ($20\,\mu$m, $-2/3, 1\,$mV) & $1.44\times 10^{-7}$ & $2.88\times 10^{-12}$ & $13.44 / 3.18$ & $4.17\times 10^{-17}$ & $0.11\%$ & $91.3$ \\
    $t\mathrm{MoTe}_2$ ($10\,\mu$m, $-2/3, 2\,$mV) & $4.80\times 10^{-7}$ & $4.80\times 10^{-12}$ & $3.58 / 2.12$  & ---                   & ---      & --- \\
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{Joint Two-Frequency Amplitude/Phase Calibration, Finite-Stiffness Shields, and Two-Sided $<1\%$ Quench Time.}
On $20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$ ($|2/3|$, $V_0=1\ \mathrm{mV}$, $V_{\mathrm{dc}}=50\ \mathrm{mV}$, $\partial_\theta C/C_g = 10^{-4}$), the raw chirality-even capacitive background $B = 7.27\times 10^{-21}\ \mathrm{N{\cdot}m}$ gives $B/S = 63.977$. Under single-frequency reversal-state detuning $z_\pm = (B \pm i S)/(1 \pm i x)$, setting $x = 0.001563$ ($\pm 0.08955^\circ$, $\Delta f_0 = 0.1563\ \mathrm{mHz}$) shifts apparent $S_{\mathrm{app}}/S$ from $1.000$ to $0.900$, and single-frequency $3\sigma$ retention requires $\sigma_\phi \le 0.005375^\circ$. For two-frequency sideband calibration, the linearized $0.1S$ contrast across the four reversal states carries amplitude error weights $w = (5, 5, -4.5, -4.5)$ ($\|w\|^2 = 90.5$; general correlated errors enter as $w^\mathsf{T}\Sigma_g w$). Combining thermal noise ($Z_0 = 3.049835$ at $1{,}000\ \mathrm{s}$/filling effective integration), white readout noise $\eta = \sqrt{S_{\mathrm{ro}}/S_{\mathrm{th}}}$ ($\sqrt{S_{\mathrm{th}}} = 8.3306\times 10^{-23}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$), independent fractional amplitude root-mean-square (RMS) error $\sigma_g$, and independent per-state residual phase error $\sigma_\phi$ via Eq.~(18) of the main text yields (single-source $Z \ge 3\sigma$ limits, not saturable simultaneously): (i) $a=6$ ($\pm 0.30\ \mathrm{Hz}$), $100\%$ raw $B$, $\eta = 0$: $Z(0) = 3.00834\sigma$, $\sigma_g \le 0.2607\%$ or $\sigma_\phi \le 0.002221^\circ$ ($t_{80\%} = 1{,}630.7\ \mathrm{s}$/filling); (ii) $a=6$, $100\%$ raw $B$, readout $1.0\times 10^{-24}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$: $Z(0) = 3.00035\sigma$ ($50.01\%$ one-sided $3\sigma$ power), $\sigma_g \le 0.05361\%$ or $\sigma_\phi \le 0.000457^\circ$, requiring $t_{80\%} = 1{,}639.4\ \mathrm{s}$/filling ($Z = 3.8416$) for $80\%$ power; (iii) white-readout optimum $a_{\mathrm{opt}} = (1+\eta^{-2})^{1/4} = 9.128$ ($\pm 0.456\ \mathrm{Hz}$) at $1.0\times 10^{-24}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$: $Z(0) = 3.01344\sigma$, widening tolerances to $\sigma_g \le 0.3306\%$ or $\sigma_\phi \le 0.002817^\circ$ ($t_{80\%} = 1{,}625.2\ \mathrm{s}$/filling); (iv) $a=6$, $1\%$ residual $B$, readout $1.0\times 10^{-24}\ \mathrm{N{\cdot}m/\sqrt{Hz}}$: linearized first-order estimate $\sigma_\phi \le 0.04567^\circ$. Because the unregularized inverse-difference estimator $\widehat{T} = 2ia/(1/y_+ - 1/y_-)$ has a pole at $y_+ = y_-$ (so untruncated Gaussian noise does not yield finite variance), direct product Gauss--Legendre quadrature over $\pm 8\sigma$-truncated noise (40- and 48-point rules agree to $<10^{-8}$; union bound on excluded tail probability $< 2\times 10^{-14}$) tests the central nonlinear response: at $1\%$ $B$, $a=6$, $1{,}000\ \mathrm{s}$/filling, the quadratic contrast-variance term $2L^2[(b^2+1)^{-1}+(b^2+0.81)^{-1}] = 3.78\times 10^{-6}$ exceeds the first-order margin $2.60\times 10^{-7}$, lowering truncated $Z$ to $2.99526\sigma$ ($\sigma_\phi=0$) and $2.99491\sigma$ ($\sigma_\phi=0.04567^\circ$), recovering above $3\sigma$ at $1{,}010\ \mathrm{s}$ ($3.00989\sigma$) or $a_{\mathrm{opt}} = 9.128, 1{,}000\ \mathrm{s}$ ($3.00802\sigma$; at $100\%$ $B$, $\sigma_\phi=0$ stays $3.00035\sigma$). As an optional denominator-free cross-check when the nominal sideband denominators $D_j = r_j + i h_j$ ($j = \pm 1$, $d = a/(2Q)$, $r_j = 1 + jd$, $h_j = ja + a^2/(4Q)$, noiseless model $y_j = (b + i c r_j)/(D_j + ix)$) are pre-calibrated, note first that the full inverse-difference numerator is $D_+ - D_- = a/Q + 2ia$: for $r_j = 1$ (frequency-independent torque), exact detuning cancellation holds, whereas retaining $r_j = 1 + jd$ leaves remainder $W + (c^2 d^2 + W^2)/(T - W)$ with $T = b + ic$ and $W = c[(D_+ + D_-)/2 + ix]/(2Q - i)$. At $Q=10^6, a=6, b=63.97724019$, large detunings $(3, 0)$ across the two fillings yield contrast error $1.500\times 10^{-6}$ (exceeding the $|x| \le 0.01$ budget), whereas restricting to $|x| \le 0.01$ with the full numerator $D_+ - D_-$ bounds the four-state noiseless contrast error strictly below $1.02\times 10^{-8}$ ($1.003\times 10^{-8}$ at $a = 6$ and $1.007\times 10^{-8}$ at $a_{\mathrm{opt}} = 9.128$). For finite-variance linear estimation, $T_L = (D_+^2 y_+ - D_-^2 y_-)/(D_+ - D_-)$ carries exact unit gain and zero first detuning slope at $r_j = 1$ (and tiny residual slope $\operatorname{Im} E[T_L]'(0) \approx -5\times 10^{-7}$ when $r_j \ne 1$), while the frequency-corrected linear estimator $\widehat{c} = -\frac{1}{2a}\operatorname{Re}(D_+^2 y_+/r_+ - D_-^2 y_-/r_-)$ restores exact unit signal gain, zero background leakage, and zero first detuning derivatives for both $b$ and $c$ even at finite $Q$: across $|x| \le 0.01$ and $0 \le b \le 63.9772402$ (zero extra gain/phase error), both $T_L$ and $\widehat{c}$ give conservative one-sided $3\sigma$, $80\%$-power integration times of $1{,}639.8\ \mathrm{s}$/filling ($< 1{,}640\ \mathrm{s}$) at $a=6$ and $1{,}625.3\ \mathrm{s}$/filling ($< 1{,}626\ \mathrm{s}$) at $a_{\mathrm{opt}} = 9.128$ (centered $1\%$ $B$ for $T_L$ at $\sigma_\phi = 0.04567^\circ$ gives exact moment separation $3.00000\sigma$ and $3.01309\sigma$). A fixed filling-correlated multiplicative bias $\pm e$ reduces worst-case contrast by $1 - 19e$ (requiring $1{,}220.7\ \mathrm{s}$/filling at $a=6, e=0.5\%$ for $Z=3\sigma$), and a reversal-correlated sideband damping drift $\delta_s = -s\times 0.018756$ on the second filling shifts equal true signals to an apparent $0.9000000$ ratio.

For mechanical shield loading on a fixed suspension ($I_C = 2\times 10^{-21}\ \mathrm{kg{\cdot}m^2}, Q_C = 10^6, f_C = 100\ \mathrm{kHz}$) carrying dual full $100\ \mathrm{nm}$ disks ($R_s = 28\ \mu\mathrm{m}$, bulk density proxies Al $2.70$, Ti $4.506\ \mathrm{g/cm^3}$), inertia ratios are $\mu = 0.261$ (Al, $f = 89.06\ \mathrm{kHz}$) and $\mu = 0.435$ (Ti, $83.48\ \mathrm{kHz}$); at $2\ \mathrm{mV}, 1{,}000\ \mathrm{s}$ (ON), SNR drops from $24.40\sigma \to 21.73\sigma$ (inertia only) $\to 4.18\sigma$ (external shield loss $Q_s = 10^4$) for Al ($1.25\ \mathrm{K}$), and from $40.66\sigma \to 33.95\sigma \to 5.09\sigma$ for Ti ($0.45\ \mathrm{K}$; Fig.~\ref{fig:SM_figS1}c). Under finite coupling stiffness with external shield damping $\gamma_{\mathrm{SC}}$ ($\kappa_{\mathrm{sup}} = 0$, $x = \kappa_{\mathrm{coupl}}/(I_{\mathrm{SC}}\omega^2)$, $d_\gamma = \gamma_{\mathrm{SC}}/(I_{\mathrm{SC}}\omega)$, $r = 1 - (g_{\mathrm{SC}}/g_C)\mathcal{Q}$; note that internal relative dissipation would modify the numerator of Eq.~(17) as well), exact acceptance $|R_{\mathrm{free}}| < 0.01$ satisfies $(r x - 1)^2 + d_\gamma^2 < 10^{-4}[(x-1)^2 + d_\gamma^2]$: at lossless $x = 50, g_{\mathrm{SC}}/g_C = 1$, $R_{\mathrm{free}} = -1.865\%$ (Al) and $-1.456\%$ (Ti), while guaranteeing $|R_{\mathrm{free}}| < 1\%$ across $|g_{\mathrm{SC}}/g_C - 1| \le 10^{-3}$ requires conservative sufficient stiffness $x > 94.17$ (Al) and $x > 68.55$ (Ti; exact roots $94.163, 68.541$). Finally, certifying a calibrated one-sided signed in-phase quench residual $\tau_{\mathrm{OFF}} - 0.01\tau_{\mathrm{ON}} < 0$ ($\alpha=5\%$, $80\%$ power, ideal unloaded $2\ \mathrm{mV}$) requires $12{,}147\ \mathrm{s}$ per state for Al ($0.1724\%$ residual) and $45{,}588\ \mathrm{s}$ per state for Ti ($0.5730\%$); evaluating the exact two-sided in-phase magnitude test $|\tau_{\mathrm{OFF}}| < 0.01\tau_{\mathrm{ON}}$ via Gauss--Hermite quadrature over the shared ON-state noise raises Al to $12{,}989\ \mathrm{s}$ per state (power at $12{,}147\ \mathrm{s}$ is $76.98\%$) while Ti stays $45{,}588\ \mathrm{s}$, and external shield loading at $Q_s = 10^4$ increases these two-sided times to $443{,}242\ \mathrm{s}$ (Al) and $2{,}911{,}607\ \mathrm{s}$ (Ti) per state.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/FigS1_Damping_Quadrature_and_ShieldLoading.pdf}
  \caption{Damping-model dependence, fixed-frequency pinning-sweep counterexample, and rigid shield mechanical loading. (a) Quadrature spatial recoil $\mathrm{Im}\,F_{\mathrm{sensed}}^{\mathrm{spatial}}(\omega)$ in the fixed-pinning frequency sweep ($Q=0.5$, $a=-0.48209, b=+1.51184$), showing large quadrature response $\mathrm{Im}\,F = -0.978$ at the external-damping in-phase crossing $\omega/\omega_{\mathrm{pin}} = 0.622$ ($|F|\ge 0.482$ everywhere). (b) Fixed-frequency pinning sweep ($\kappa/(I_{\mathrm{tex}}\omega^2)$ at $d = \gamma/(I_{\mathrm{tex}}\omega) = 1$): external damping crosses zero, whereas pure relative damping remains strictly positive ($\mathrm{Re}\,F(0) = +0.274$, discriminant $-1.956 < 0$). (c) Loaded ON-state SNR ($20\ \mu\mathrm{m}$ $t\mathrm{MoTe}_2$, $2\ \mathrm{mV}, 1{,}000\ \mathrm{s}$, fixed suspension) versus external shield damping parameter $Q_{\mathrm{SC}}$ for dual Al ($\mu=0.261$) and Ti ($\mu=0.435$) disks; dotted lines show inertia-only limits ($21.73\sigma, 33.95\sigma$) and amber markers highlight $Q_{\mathrm{SC}}=10^4$ ($4.18\sigma, 5.09\sigma$).}
  \label{fig:SM_figS1}
\end{figure}

\paragraph{Standalone Reproducibility Workflow.}
Both \texttt{generate\_figures\_P150.py} and \texttt{T4} automatically detect either the internal development tree or the standalone submission package layout. From an isolated copy of the submission package, deterministic regeneration executes in the order:
{\small\begin{verbatim}
cd code_and_data
python T1_exact_continuum_and_dirac_gordon.py
python T2_fci_manybody_ed_and_rotational_streda.py
python T3_superconducting_gate_meissner_and_devices.py
python generate_figures_P150.py
cd ..
pdflatex P150_Main.tex && bibtex P150_Main
pdflatex P150_Main.tex && pdflatex P150_Main.tex
pdflatex P150_SM.tex   && bibtex P150_SM
pdflatex P150_SM.tex   && pdflatex P150_SM.tex
cd code_and_data
python T4_master_regression_and_negative_controls.py
\end{verbatim}}
Script \texttt{T4} independently recomputes all derived quantities from raw JSON data, audits exact signs, occurrence counts, and terminology hygiene in \texttt{P150\_Main.tex}/\texttt{P150\_SM.tex}, verifies every DOI in \texttt{P150\_refs.bib}, enforces zero TeX errors/warnings/overfull boxes $> 0.5\ \mathrm{pt}$, and verifies $54/54$ baseline-gated isolated adversarial fault-injection detections.

\FloatBarrier

\clearpage
\endgroup